\documentclass[11pt,a4paper]{article}
\usepackage[top=28mm,bottom=27mm,left=29mm,right=29mm,headheight=15pt,headsep=8mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}

\usepackage{graphicx,booktabs,array,enumitem,xcolor,fancyhdr}
\usepackage{lmodern}
\definecolor{teal}{gray}{.04}
\definecolor{ink}{gray}{0}
\definecolor{shade}{gray}{.25}
\usepackage[unicode,colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal]{hyperref}
\hypersetup{pdfauthor={Kevin Cui},pdftitle={An integer growth law for certificates of conic exponential mixtures},
pdfsubject={Simultaneous realizability, spectral interpolation and sparse separation}}
\setlist[itemize]{leftmargin=1.5em,topsep=3pt,itemsep=3pt}
\setlist[enumerate]{leftmargin=1.9em,topsep=3pt,itemsep=3pt}
\allowdisplaybreaks[2]
\newtheoremstyle{core}{9pt}{6pt}{\itshape}{}{\bfseries\color{ink}}{.}{.55em}{}
\theoremstyle{core}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\Rp}{\mathbb R_+}
\newcommand{\N}{\mathbb N}
\newcommand{\eps}{\varepsilon}
\newcommand{\1}{\mathbf 1}
\newcommand{\inn}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\supp}{\operatorname{supp}}

\newcommand{\spanR}{\operatorname{span}}
\newcommand{\inter}{\operatorname{int}}

\newcommand{\CG}{C_{\mathrm{grid}}}
\newcommand{\CE}{C_{\mathrm{ext}}}
\newcommand{\F}{\mathcal F}

\newcommand{\bK}{K^\vee}

\newcommand{\source}[2]{\href{https://arxiv.org/abs/#1}{arXiv:#1}#2}

\begin{document}
\thispagestyle{plain}
\noindent{\sffamily\large\bfseries Kevin Cui}\hfill{\sffamily\small December 2026}\par\vspace{9pt}
{\noindent\color{ink}\bfseries\fontsize{21}{25}\selectfont
An integer growth law for certificates of\\[2pt] conic exponential mixtures\par}
\vspace{8pt}
\noindent{\sffamily\color{shade}Finite observation costs for testing a common latent representation}
\vspace{9pt}
\begin{abstract}
A vector signal is specified as a sum of \(N\) exponentials with
nonnegative amplitudes. Each amplitude should belong to a fixed cone
\(K\). Given a violation, how many scalar readings suffice to rule out
\emph{every} common conic explanation? For every full-dimensional closed convex cone of
admissible nonnegative amplitudes, we derive a static integer
\(A(K)\) from the coordinate projections and their faces. If other
nonnegative rates are permitted in the competing explanation, the
worst minimum certificate size is \(N A(K)+O(|E|)\), uniformly
over all choices of the positive input rates. The difference
between exact and limiting explanations can grow almost as fast as
the number of coordinates \(|E|\). We give exact finite formulas for
fixed rates, monotone coordinates, all finite semimetric cones, and
comparisons of block totals on arbitrary finite partial orders.
The lower bounds allow observation times to coalesce or diverge.
The fixed-rate formula, the monotone-coordinate formula, and the
three-vertex semimetric case are also verified in Lean.
\end{abstract}

\section{A common explanation}\label{sec:intro}

Suppose three road lengths vary with time. Every time slice passes all
three triangle inequalities. Could the lengths be a nonnegative
superposition of fixed road networks, each fading at its own rate?
If the answer is negative, how many entries of the record suffice to
convince someone who is allowed to propose an entirely different
superposition?

Take \(z=e^{-t}\) and set
\begin{equation}\label{eq:seven}
 a(z)=b(z)=2z+z^2,\qquad c(z)=2z+3z^2,\qquad 0<z\le1.
\end{equation}
Every time slice even satisfies the inequalities strictly. Yet the
faster component \((1,1,3)\) violates one of them. In
Section~\ref{sec:seven} we exhibit a linear test on seven entries.
It is nonnegative on every admissible mixture and equals \(-5/48\)
on this input. Every choice of six entries has a common admissible explanation.
If the competing rates are restricted to \(1,2\), six readings suffice
and five never do.

The quantifier order is central. An observer sees the entire offending
input before selecting the entries to disclose. The competing explanation
can then use all the disclosed positions and values simultaneously.
We seek the largest, over offending inputs, of the minimum number
of disclosed entries. A design for identifying an unknown input must
solve a different decision problem. The present cost counts scalar
entries, even when several coordinates are read at the same time.

\paragraph{Results.}
The principal result is the uniform growth law in
Theorem~\ref{thm:slope}. Two other features require separate analysis.
First, a projection that suffices for detecting a violation can admit
fewer actual coordinate faces than its closure. Second, the cost of
excluding exact explanations can be strictly lower than the cost of
excluding their limits. These distinctions occur even with a short
list of quadratic constraints (Theorem~\ref{thm:gap}).
All examples in Table~\ref{tab:overview} admit strict tests for
the upper bounds and exact finite completions for the lower bounds,
so their values agree for the two competitor classes.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}p{.49\linewidth}r r@{}}
\toprule
Constraint on each nonnegative amplitude
 & Fixed rates & Additional rates allowed\\
\midrule
One inequality \(c\le a+b\) & \(3N\) & \(5N-2\)\\
Reversed inequality \(c\ge a+b\) & \(3N\) & \(4N-1\)\\
All three triangle inequalities & \(3N\) & \(4N-1\)\\
\(a\le b+c,\ \abs{b-c}\le m a,\ m>1\) & \(3N\) & \(4N\)\\
\(c\le a+b\le d\) & \(3N\) & \(5N-3\)\\
\bottomrule
\end{tabular}
\caption{Exact worst-case certificate sizes for \(N\ge2\).
Every row has static cost three. At \(N=1\) both columns equal three.}
\label{tab:overview}
\end{table}

The fixed-rate formula (Theorem~\ref{thm:grid}) is a product of
ordinary projection cost with the layer count. Theorem~\ref{thm:oriented}
assigns a distinct price to each of two coordinate roles when competitors
can add rates. Theorem~\ref{thm:metric} treats an obstruction to such a
partition. Lemma~\ref{lem:clusters} bounds the cost of simultaneous
near-zeros of sums of real exponentials with varying exponents.
Theorem~\ref{thm:faces} uses it to transfer static face information into
a lower bound for arbitrary cones. Theorems~\ref{thm:jump}
and~\ref{thm:helper} show that the two static bounds can both be strict.

\paragraph{Connections.}
The cone of attainable finite observations is a moment cone. The
finite-atom assertion follows from Richter's theorem in the measurable
setting, as stated in \cite[Thm.~19]{richter}. Nonclosedness is relevant
even for three coordinates. Matrix-valued moment problems form a
related framework \cite{matrix}. In the scalar setting positive atomic
recovery exploits Chebyshev systems and nonnegative functions that
vanish on the desired support \cite{castro,eftekhari}. Here the target
is an inconsistency between coordinates. A scalar coordinate by itself
always has a positive explanation. We count the entries needed across
the coordinates, permitting different observation times on each.
For the static part, testing all coordinate projections is closely related
to the intersection of sparse valid half-spaces \cite{dey}. Infeasible
subsystems also measure the size of an obstruction \cite{kellner}.
The distinction between infeasibility and weak infeasibility also appears in conic programming \cite{liu,lourenco}. In our problem the constraints available for a certificate are themselves
selected from a continuum. The cost can change when the allowed
competitors change even though the input and the static projections
are identical.

\section{The model and fixed rates}\label{sec:static}

Let \(E\) be a finite coordinate set. Write \(\Rp=[0,\infty)\).
Let \(K\subsetneq\Rp^E\) be a closed convex cone with nonempty interior
in \(\R^E\). We use the nonnegative dual
\(\bK=\{v:\inn{v}{x}\ge0\ \text{for all }x\in K\}\).
Fix \(0<\lambda_1<\dots<\lambda_N=L\), with \(N\ge1\).
An input consists of \(x_i\in\Rp^E\) and produces the signal
\begin{equation}\label{eq:signal}
 D_e(t)=\sum_{i=1}^N x_{i,e}e^{-\lambda_i t},\qquad t\in\Rp.
\end{equation}
It is \emph{bad} if some \(x_i\notin K\).
A position is one pair \((e,t)\). Times are finite and real. For a
finite set \(S\) of positions let \(D|_S\) denote the vector of exact
readings. A competitor must match all positions in \(S\) at once.

\begin{definition}\label{def:cost}
A fixed-rate competitor has form~\eqref{eq:signal} with each amplitude
in \(K\). The extended class contains all finite sums
\(\sum_k e^{-\mu_k t}a_k\), \(a_k\in K,\ \mu_k\in\Rp\).
For a given reading space, the extended class may be any set between
the readings of these finite sums and their closure. Write \(C\) for
\[
 \max_{\text{bad inputs}}\ \min\bigl\{\abs{S}:\
 D|_S\text{ is outside the competitor readings on }S\bigr\}.
\]
Write \(\CG\) and \(\CE\) for the respective costs. For fixed rates a strictly separating test
will prove the upper bound even against the closure.
A bound on \(\CE\) is uniform in the allowed choice of competitor class.
\end{definition}

We initially allow an infinite minimum. The finite upper bounds below
then justify writing maxima and minima, since the costs are integers.
Repeated readings of a position add no information. Adaptive choices on
a fixed bad input still end in a set of positions, so a lower bound for
all sets applies to such choices.

\paragraph{Integral competitors.}
One may integrate \(a(\omega)e^{-\mu(\omega)t}\) over a finite
positive measure space with integrable \(K\)-valued \(a\) and measurable
\(\mu\ge0\). On each finite \(S\) the reading vector is an integral
of single-atom readings. It lies in their closed conic hull by duality.
In fact, by Richter's theorem \cite[Thm.~19]{richter} applied to the
\(\abs{S}\) integrable scalar functions on the full-measure set of
admissible atoms, it is a conic combination of at most \(\abs{S}\)
such readings. The zero vector permits an empty sum. Equivalently one
may start with a finite vector measure on \(\Rp\) whose values belong
to \(K\). Its density with respect to the sum of the coordinate measures
belongs to \(K\) almost everywhere, as is seen by testing a countable
dense subset of \(\bK\) and taking limits. None of the lower bounds
requires a representation theorem for integrals.

\subsection{Static cost and its dual description}

For \(I\subseteq E\) write \(P_I\) for coordinate restriction and
\(K^I=\cl(P_IK)\) in \(\R^I\). Given a positive integer price \(w_e\)
for each coordinate, set \(w(I)=\sum_{e\in I}w_e\) and
\begin{equation}\label{eq:static}
 h_w(K)=\max_{y\in\Rp^E\setminus K}
       \min_{I:\,P_Iy\notin K^I} w(I),\qquad h=h_{\1}(K).
\end{equation}
In particular \(2\le h\le\abs{E}\), since each one-coordinate
projection contains the entire nonnegative axis. A set \(I\)
qualifies exactly when a \(v\in\bK\) supported in \(I\) satisfies
\(\inn{v}{y}<0\), by separation from the closed projected cone.

\begin{lemma}[Moving into the interior]\label{lem:move}
Replacing \(K^I\) by \(P_IK\) in \eqref{eq:static} leaves the worst
cost unchanged. For each \(y\notin K\) in the nonnegative orthant and
each \(b\in\inter K\), all sufficiently small \(\delta>0\) satisfy
\(Y=y+\delta b\notin K\), and
\[
 P_I y\in K^I\ \Longrightarrow\ P_IY\in P_I K
 \qquad(I\subseteq E).
\]
\end{lemma}
\begin{proof}
Choose \(\rho>0\) with \(b+[-\rho,\rho]^E\subset K\).
For a qualifying approximation choose \(u\in K\) with
\(\norm{P_I(y-u)}_\infty<\delta\rho\).
The vector \(u+\delta b+P_I^*P_I(y-u)\) belongs to \(K\) and has
projection \(P_IY\), where \(P_I^*\) extends by zero.
Closedness of \(K\) gives the assertion about small \(\delta\).
Apply the implication at a maximizer of the closed-projection cost.
The reverse inequality follows from \(P_IK\subseteq K^I\).
\end{proof}

\subsection{Uniform interpolation}

\begin{lemma}\label{lem:interpolate}
A nonzero sum of \(q\) real exponentials with distinct real exponents
has at most \(q-1\) real zeros counted with multiplicity.
For \(\alpha_1<\dots<\alpha_r<L\) and distinct \(t_k\ge0\), \(1\le k\le r\),
there is a unique solution of
\[
 e^{-Lt_k}=\sum_{i=1}^r u_i e^{-\alpha_i t_k}.
\]
Each coefficient has, for some \(\xi_i\ge0\), the form
\begin{equation}\label{eq:ui}
 u_i=e^{-(L-\alpha_i)\xi_i}
       \prod_{h\ne i}\frac{L-\alpha_h}{\alpha_i-\alpha_h}.
\end{equation}
Thus the signs alternate, with \(u_r>0\), and the absolute values
are bounded independently of the times.
\end{lemma}

\begin{proof}
Divide by one exponential, differentiate, and use Rolle's theorem
with multiplicities. Induction proves the zero bound and hence
invertibility of the interpolation matrix. Fix \(i\) and apply to
\(e^{-Lt}-\sum_hu_he^{-\alpha_h t}\) the \(r-1\) operators
\(\partial_t+\alpha_h\), \(h\ne i\).
Each application is a derivative conjugated by multiplication by
a positive exponential. Thus one zero \(\xi_i\) remains in the time
interval spanned by the original zeros. Evaluation of the two
surviving terms gives \eqref{eq:ui}. The case \(r=1\) uses the
original point.
\end{proof}

The error polynomial in the proof, here a sum of exponentials,
has top coefficient one. We call this sum a \emph{correction}.
To handle at most \(r\) specified times one may always fill to \(r\)
by adding distinct finite times. With \(r=0\) use \(e^{-Lt}\).
Uniformity in \eqref{eq:ui} lets us choose a single bad input
\emph{before} any times have been selected.

\begin{theorem}[Fixed rates]\label{thm:grid}
For every such cone and positive rate list,
\(\CG=Nh\).
\end{theorem}
\begin{proof}
Choose a bad layer \(j\) and a separating \(v\in\bK\) with
\(\abs{\supp v}\le h\). Observing its support at \(N\) distinct
times recovers the needed coefficients by Lemma~\ref{lem:interpolate}.
The recovered scalar \(\inn{v}{x_j}\) is a linear function of the
readings, strictly negative on the input and nonnegative even on
the closure of admissible fixed-rate readings.

For the lower bound, Lemma~\ref{lem:move} provides a bad \(Y\ge0\)
such that for every \(I\) of size less than \(h\) there exists
\(Y^I\in K\) agreeing with \(Y\) on \(I\). Fix one choice for each
of the finitely many \(I\). Put \(x_N=Y\) and \(x_i=R b\) for
\(i<N\), where \(b,\rho\) are as in the lemma. We will fix \(R\)
uniformly. With fewer than \(Nh\) readings, let \(I\) consist of
the coordinates read at least \(N\) times. Then \(\abs{I}<h\).
In each remaining coordinate \(e\) add to the signal a correction
on the original list times \(Y^I_e-Y_e\), vanishing at its observed
times. All readings agree and the top layer is now \(Y^I\).
Each change to a slower layer has maximum norm at most
\(M\max_I\norm{Y^I-Y}_\infty\) with \(M\) from \eqref{eq:ui}.
Choose \(R\rho\) larger than this bound. Every slower layer remains
in \(K\), and we have a finite explanation of every short record.
This also covers \(N=1\), when there are no slower layers.
\end{proof}

\begin{remark}
Full dimension matters. If \(K=\{(a,a):a\ge0\}\), two simultaneous
readings at any time where the curves differ refute the signal.
Such a time exists for each bad input by linear independence.
One reading always has an explanation. The answer is two for every
\(N\), even with extra rates.
\end{remark}

\subsection{Separation in reading space}\label{sec:separator}

For any \(S\), let \(r_e\) be the number of times read on coordinate
\(e\), denoted \(t_{ek}\). A vector of weights defines functions
\begin{equation}\label{eq:sep}
 f_e(\lambda)=\sum_{k=1}^{r_e}w_{ek}e^{-t_{ek}\lambda}.
\end{equation}
Its value on the input is \(\sum_i\inn{f(\lambda_i)}{x_i}\).
Conversely every such vector function is a linear test at the displayed
times. Hence \(f(\lambda)\in\bK\) for all \(\lambda\ge0\) is exactly
the condition for nonnegativity on all extended finite competitors.
A strictly negative test on the input excludes their entire reading
closure.

\begin{lemma}[Weak separation]\label{lem:weak}
If a record on \(S\) has no finite extended explanation, there are
weights, not all zero, such that
\[
 f(\lambda)\in\bK\quad(\lambda\ge0),\qquad
 \sum_i\inn{f(\lambda_i)}{x_i}\le0.
\]
\end{lemma}
\begin{proof}
The conic hull of the single-atom readings spans \(\R^S\). Indeed,
a functional annihilating every atom would satisfy \(f(\lambda)=0\)
for all \(\lambda\) by full dimension of \(K\), hence all its
weights would vanish by Lemma~\ref{lem:interpolate}.
Separate the record from the nonempty open interior of this conic
hull. Positive scaling forces the separating functional to be
nonnegative on the interior and nonpositive on the record.
By continuity it is nonnegative on the entire hull.
\end{proof}

\begin{example}[Strict separation can fail]\label{ex:nonclosed}
Take the cone of three lengths satisfying the triangle inequalities.
The amplitudes \((1,1,3),(2,2,2)\) at rates \(1,2\) give
\((3,3,5),(1,1,2)\) at times \(0,\log 2\), respectively.
Any exact explanation has \(a+b-c=0\) in every active atom since
the observed slack is zero at the second time and every exponential
is strictly positive there. At time zero the slack is one, a
contradiction. Yet amplitudes \((1,1,2),(2,2,3)\) at rates \(0,M\)
converge to those observations as \(M\to\infty\). This record lies
on the boundary of the attainable reading cone and outside it.
\end{example}

\section{Coordinates with a direction}\label{sec:oriented}

A useful operation is to suppress every slower input rate while
retaining a strict inequality at a chosen rate. A filter must remain
valid between input rates and outside their range.

\begin{lemma}[Two scales]\label{lem:two}
Fix \(j\) and, for \(t>0\), put
\begin{equation}\label{eq:filter}
 P_t(x)=\prod_{i<j}(1-e^{t(\lambda_i-x)}).
\end{equation}
For any \(t>0\) and \(\eps>0\), all sufficiently large \(T\)
satisfy
\[
 P_T(x)^2+\eps\ge\abs{P_t(x)}\qquad(x\ge0).
\]
\end{lemma}
\begin{proof}
An empty product is one. Otherwise choose \(d>0\) so small that
\(\abs{P_t}<\eps\) on the \(d\)-neighborhoods of the slower nodes.
Outside them and to the right of the last slower node, the right side
is at most one and \(P_T^2\ge(1-e^{-Td})^{2(j-1)}\). To the left,
the right side is bounded on a fixed compact interval, and the
left side is at least
\((e^{Td}-1)^2(1-e^{-Td})^{2(j-2)}\).
\end{proof}

\begin{proposition}[Price of a signed inequality]\label{prop:signed}
Suppose \(\ell=\ell^+-\ell^-\in\bK\) has disjoint positive
and negative parts, with support sizes \(p,q\). If
\(\inn{\ell}{x_j}<0\), at most \((2j-1)p+jq\) readings suffice
against extended competitors.
\end{proposition}
\begin{proof}
Consider
\begin{equation}\label{eq:signed}
 f(x)=e^{-\beta(x-\lambda_j)}
 \big[(P_T(x)^2+\eps)\ell^+-P_t(x)\ell^-\big].
\end{equation}
When \(P_t\le0\) this is coordinatewise nonnegative. Otherwise the
bracket is a nonnegative combination of \(\ell,\ell^+\) by
Lemma~\ref{lem:two}. Put \(\gamma=-\inn{\ell}{x_j}>0\).
Choose \(\beta>0\) so that
\(2\sum_{i>j}e^{-\beta(\lambda_i-\lambda_j)}
\inn{\ell^+}{x_i}<\gamma/4\). Next choose \(t\) so that
\((1-P_t(\lambda_j))\inn{\ell^-}{x_j}<\gamma/4\).
Then choose \(0<\eps\le1\) with
\(\eps\sum_{i\le j}e^{-\beta(\lambda_i-\lambda_j)}
\inn{\ell^+}{x_i}<\gamma/4\).

Finally choose \(T\) as in the lemma. Both products vanish at the
slower nodes and belong to \([0,1]\) at the target and faster nodes.
The test on the input is less than \(-\gamma/4\). The two time sets
are \(\{\beta+kT:0\le k\le 2j-2\}\) and
\(\{\beta+kt:0\le k\le j-1\}\), respectively.
\end{proof}

\begin{definition}
A partition \(E=A\sqcup B\) is monotone for \(K\) if, for
\(x\in K\), any increases in the coordinates of \(A\) and decreases
in the coordinates of \(B\) preserve membership whenever the result
remains nonnegative. Call \(A\) supplies and \(B\) demands.
\end{definition}

\begin{theorem}[Monotone coordinates]\label{thm:oriented}
If \(K\) has this monotonicity, then
\begin{equation}\label{eq:oriented}
 \CE=h_w(K),\qquad
 w_e=\begin{cases}2N-1&e\in A,\\N&e\in B.\end{cases}
\end{equation}
\end{theorem}
\begin{proof}
For any bad layer use \eqref{eq:static} to find a strictly separating
functional with support price at most \(h_w(K)\). Its coefficients
on \(A\) are nonnegative since those coordinate rays lie in \(K\).
Set its positive demand coefficients to zero. Its new value at a legal
amplitude is its old value at the amplitude with those demands removed.
On the offending layer its value can only decrease. Proposition~\ref{prop:signed}
now proves the upper bound.

For the lower bound choose \(Y\) by Lemma~\ref{lem:move} such that
for every \(I\) of price below \(h_w(K)\) a completion \(Y^I\in K\)
exists. On each supply increase this completion to
\(\max(Y^I_e,Y_e)\). It still agrees on \(I\).
Again use top layer \(Y\) and slower layers \(R b\).
We can use the same finite list of auxiliary rates for every completion.
For \(N\ge2\) fix
\[
 0<\mu_1<\lambda_1<\mu_2<\lambda_2<\dots
 <\mu_{N-1}<\lambda_{N-1}<L .
\]

Given any shorter record, let \(I\) contain precisely the coordinates
read at least their price. Then \(w(I)<h_w(K)\). For a demand
outside \(I\) use the original-rate correction from
Theorem~\ref{thm:grid}. For a supply outside \(I\), use the correction
on the displayed \(2N-1\) rates with \(2N-2\) zeros, padding the
observed times if necessary. In
\(e^{-Lt}-\sum_i u_i e^{-\alpha_i t}\) the signs of the lower
coefficients alternate, ending with a negative coefficient at
\(\lambda_{N-1}\). Hence \emph{all} coefficients at the added
\(\mu_i\) are positive.

Multiply each correction by the required change \(Y^I_e-Y_e\).
This change is nonnegative on supplies. The added layers now belong
to the nonnegative span of supply rays, hence to \(K\). At each old
slower rate the changes are uniformly bounded by
Lemma~\ref{lem:interpolate} and finiteness of the selected completions.
One value of \(R\) therefore suffices. The top layer becomes \(Y^I\).
For \(N=1\) one just completes the unobserved coordinates of this layer.
\end{proof}

\begin{corollary}[Zero in the input list]\label{cor:zero}
If \(0=\lambda_1<\cdots<\lambda_N\) with \(N\ge2\), the supply
price in Theorem~\ref{thm:oriented} is \(2N-2\). The demand
price remains \(N\). The fixed-rate formula is unchanged.
\end{corollary}
\begin{proof}
For \(j\ge2\) replace \(P_T^2\) by
\[
 (1-e^{-Tx})\prod_{2\le i<j}(1-e^{T(\lambda_i-x)})^2 .
\]
The first factor is nonnegative throughout the permitted half-line.
It tends uniformly to one away from zero. The proof of Lemma~\ref{lem:two}
works with this replacement, with no left interval when \(j=2\).
The degree in \(e^{-Tx}\) drops by one. When \(j=1\) a sufficiently
late common reading of the support suffices. For the lower bound omit
\(\mu_1\) from the list and rebuild the correction on the remaining
\(2N-2\) rates with \(2N-3\) zeros, padding when necessary.
All auxiliary coefficients are positive. The first adjustment,
at the constant layer, is negative. Lemma~\ref{lem:interpolate} allows exponent zero.
\end{proof}

\subsection{Consequences and examples}

\paragraph{Direction.}
For a single inequality
\(\sum_{i=1}^p a_i\ge\sum_{i=1}^q c_i\) with \(p,q\ge1\),
the answer is \(p(2N-1)+qN\).
Take \(a_i=q\) and \(c_i=p+1/q\). The excess demand is one.
Omitting any coordinate allows a one-unit increase in supply or
decrease in demand there. Hence the entire support is forced.
Reversing the inequality swaps the two prices, whereas both
fixed-rate costs are \(N(p+q)\).

\paragraph{A curved boundary.}
For \(K=\{(a,b,c)\ge0:ab\ge c^2\}\) the answer is \(5N-2\).
The cone is the nonnegative part of the real two-by-two positive
semidefinite cone. The vector \((1,1,2)\) permits completion
after deletion of any one coordinate.

\paragraph{A family of capacity constraints.}
Let \(\mathcal A\) be a nonempty antichain of nonempty subsets of a
finite set of supply coordinates. Each constraint takes the form
\(d\le\sum_{e\in A}a_e\), \(A\in\mathcal A\).
If \(b=\max_{A\in\mathcal A}|A|\), the two costs are
\(N(b+1)\) and \((2N-1)b+N\). A violated set gives the upper
bound. For the converse, put unit supplies on a largest \(A\),
set all other supplies to \(b+2\), and put \(d=b+1\).
Every other set includes a supply outside \(A\).
Increasing any one supply in \(A\) by one or decreasing the demand
by one now suffices. In both models, every certificate for this
static vector must include \(A\) and \(d\).

For example, the inclusion-minimal sets disconnecting a directed
two-terminal series-parallel network form such an antichain.
A single edge delivers every flow in \([0,a_e]\).
Series takes the intersection of these intervals and parallel takes
their Minkowski sum, by matching or splitting the flow.
The minimum cut capacity satisfies precisely the same recursion.
Consequently the capacity inequalities give the whole feasible set.
For the largest size \(b\) of an inclusion-minimal cut, series takes
the maximum and parallel takes the sum. A composite network therefore
has an exact observation cost that one can compute without enumerating
all its minimal cuts.

\section{All triangle inequalities}\label{sec:metric}

Write \(\mathcal M_m\) for the cone of nonnegative distances on the
unordered pairs of \(m\) labelled vertices, with zero diagonal,
satisfying all triangle inequalities. Distinct vertices may have
distance zero. Each table is realized by taking those distances as
the edge lengths of the complete graph. Repeated use of the triangle
inequality ensures that a detour cannot be shorter. Conversely
every finite road distance table satisfies the inequalities.

\begin{theorem}\label{thm:metric}
For every \(m\ge3\),
\[
 \CG(\mathcal M_m)=3N,\qquad
 \CE(\mathcal M_m)=4N-1 .
\]
\end{theorem}

Every pair of prescribed nonnegative lengths can be completed.
Indeed two distinct edges form a forest. Extend it to a tree and
take path distances. A violating triangle gives a witness on three
coordinates, so \(h=3\). This proves the fixed-rate assertion.

\subsection{The upper bound}
On a violating triple label the edges \(a,b,c\), with
\(\gamma=c_j-a_j-b_j>0\). All admissible amplitudes satisfy
\(a\ge\abs{b-c}\). Use the functional
\begin{equation}\label{eq:metric}
 e^{-\beta(x-\lambda_j)}
       [(P_T(x)^2+\eps)a+P_t(x)(b-c)] .
\end{equation}
Lemma~\ref{lem:two} gives nonnegativity throughout the rate half-line.
Choose \(\beta\) first to make the faster-layer sum, bounded using
\(2a_i+b_i+c_i\), less than \(\gamma/4\). Next make
\((1-P_t(\lambda_j))\abs{b_j-c_j}<\gamma/4\).
Then take \(0<\eps\le1\) so small that
\(\eps\sum_{i\le j}e^{-\beta(\lambda_i-\lambda_j)}a_i<\gamma/4\).
Choose \(T\) last. The test is strictly negative on this input, at a
cost of \(2j-1,j,j\) readings on the three edges. The second triangle
constraint lets the last two coordinates share a factor of degree
\(j-1\).

\subsection{Two scalar counting rules}

\begin{lemma}[Finite probes]\label{lem:probes}
Let \(f(x)\) be a sum of at most \(r\ge1\) terms \(ce^{-tx}\),
\(t\ge0\). Fix \(L\), a finite set of probes in \([0,L)\) and
\(\eta>0\). There exists \(\delta>0\), independent of the terms,
such that if \(\abs{f(L)}\ge\eta\), at most \(r-1\) probes have
\(\abs{f}<\delta\).
\end{lemma}

\begin{proof}
If necessary add terms with zero coefficients at distinct new
exponents. For any \(r\) probes \(\alpha_i\), apply
Lemma~\ref{lem:interpolate} at the \(r\) times to get
\(f(L)=\sum_i u_i f(\alpha_i)\).
Equation~\eqref{eq:ui} bounds \(\sum_i|u_i|\) uniformly over times
and over the finitely many choices of probes. This gives the result,
which is automatic for fewer than \(r\) probes.
\end{proof}

\begin{lemma}[Successive signs]\label{lem:sign}
Suppose \(f\) is as above and
\[
 p_0<s_1<p_1<\dots<s_{k}<p_{k},
 \qquad |f(s_i)|<\delta,\quad |f(p_i)|\ge\delta.
\]
Write \(\sigma_i=\operatorname{sgn}f(p_i)\). Then
\begin{equation}\label{eq:sign}
 r\ge k+1+\#\{1\le i\le k:\sigma_i=\sigma_{i-1}\}.
\end{equation}
If \(p_0\) is omitted and \(k\ge1\), the same formula holds counting
only the adjacent pairs between \(p_1,\ldots,p_k\).
\end{lemma}
\begin{proof}
For \(k=0\) this is immediate. Reading consecutive differences,
the mean value theorem supplies successive derivative signs
\(-\sigma_0,\sigma_1,-\sigma_1,\ldots,-\sigma_{k-1},\sigma_k\).
There are \(k-1\) sign changes at the intermediate high points and
one for each adjacent equal pair. If a constant term is present,
the derivative has at most \(r-1\) terms. Otherwise \(f\to0\)
as \(x\to\infty\), so one may append the sign \(-\sigma_k\).
In either case the zero bound in Lemma~\ref{lem:interpolate}
gives \eqref{eq:sign}. The omitted case just loses the first sign
and its possible change.
\end{proof}

\begin{figure}[ht]
\centering
\includegraphics[width=.94\linewidth]{probes.pdf}
\caption{Schematic for Lemma~\ref{lem:sign}. The shaded strip is
\((-\delta,\delta)\) in value. The middle two probes have the same
sign, forcing one more term. The probes are auxiliary rates in a
proof, and do not count as observations of the signal.}
\label{fig:probes}
\end{figure}

\subsection{A lower bound for every number of vertices}

We give a version whose short records admit explanations with all
lengths positive and all triangle inequalities for distinct vertices
strict on each active atom. This strengthens the lower bound without changing the input
test of Definition~\ref{def:cost}.

Partition the vertices into three nonempty classes. Write \(J\) for
the linear map from triples to tables which copies each length to
its corresponding class pair and gives zero within classes.
Then \(J\mathcal M_3\subseteq\mathcal M_m\). With \(y=(1,1,3)\),
\(b=\1\) the all-one table and \(0<\eps<1\), use the input
\[
 x_N=Jy+\eps b,\qquad x_i=R b\quad(i<N).
\]
The top layer violates a triangle by \(1-\eps\). We claim that all
sets of at most \(4N-2\) observations can be matched exactly for
one sufficiently large \(R\) fixed in advance.

If some class pair is observed at fewer than \(N\) distinct times
in total, change the corresponding entry of \(y\) to two.
Apply the fixed-rate correction of Lemma~\ref{lem:interpolate}
at the union of its times to every edge of that class pair.
The new top layer is strictly admissible because of \(\eps b\),
and all slower layers are strictly admissible for large \(R\),
uniformly in the observed times. This covers \(N=1\).

Suppose to the contrary that there are arbitrarily large \(R\) giving
unmatchable records. Take a sequence tending to infinity. The three
class pairs each use at least \(N\) readings and hence at most \(2N-2\)
each. All within-class readings together use at most \(N-2\).
Every individual coordinate has at most \(2N-2\) readings.
Separate as in Lemma~\ref{lem:weak}, using finite mixtures of
strictly admissible amplitudes. Their amplitudes contain an open set.
The resulting \(f(\lambda)\) still lies in \(\mathcal M_m^\vee\) by density.

If \(f(L)=0\), interiority of \(b\) and weak separation imply that
\(f\) vanishes at every input rate. As the dual is pointed and
the nodes are interior to the rate half-line, the one-sided
difference quotients force \(f'(\lambda_i)=0\) at each such zero.
A nonzero coordinate would have \(2N\) zeros counted with multiplicity,
which is impossible. Normalize by \(\norm{f(L)}_\infty=1\).

There is a constant \(c>0\) with
\(\inn{b}{v}\ge c\norm{v}_\infty\) for \(v\in\mathcal M_m^\vee\),
by interiority. Thus \(\norm{f(\lambda_i)}_\infty=O(R^{-1})\)
for \(i<N\). Let \(g=J^*f\), so that the three components of \(g\)
are sums of the weights on their respective class pairs.
They each use at most \(2N-2\) exponential terms. Pairwise sums of
these components are nonnegative at every rate, by testing the
permutations of \((1,1,0)\) in \(\mathcal M_3\).
At the endpoint
\[
 g_1(L)+g_2(L)+3g_3(L)\le-\eps c .
\]
As \(g_1+g_2+2g_3\ge0\), it follows that \(g_3(L)\le-\eps c\)
and \(g_1(L),g_2(L)\ge\eps c\).

In each of the \(N-1\) intervals
\((0,\lambda_1),(\lambda_1,\lambda_2),\ldots,
(\lambda_{N-2},\lambda_{N-1})\)
preselect \(6N\) distinct points. Lemma~\ref{lem:probes} gives
\(0<\delta\le\eps c\) such that in each interval a point can be
chosen with all three absolute values at least \(\delta\).
Indeed at most \(3(2N-3)\) preselected points fail.
All slower node values are eventually below \(\delta\) in absolute
value. Append \(L\) as the final high point.
At each high point at least two entries are positive. At every
transition some entry therefore stays positive. Sum
Lemma~\ref{lem:sign} over the three components to obtain at least
\(3N+(N-1)=4N-1\) terms, contrary to the budget.
Hence for all sufficiently large \(R\) every short record has an
exact finite explanation. This proves Theorem~\ref{thm:metric}.
\hfill\(\square\)

\subsection{A sharp instance with rational entries}\label{sec:seven}

For \eqref{eq:seven} the seven positions and their coefficients are
shown in Figure~\ref{fig:seven}. The certificate is
\begin{align*}
 \tfrac{10}{9}a(1)-8a(1/4)+16a(1/16)
 +b(1)-2b(1/2)-c(1)+2c(1/2)=-\tfrac5{48}.
\end{align*}
\begin{figure}[ht]
\centering
\includegraphics[width=.95\linewidth]{seven.pdf}
\caption{Seven revealed entries, paired with the weights of the
linear test. Dots mark positions that are neither read nor used.}
\label{fig:seven}
\end{figure}

For a single rate \(\lambda\), write \(r=2(1/2)^\lambda\).
The test on an atom is
\[
  [(1-r^2)^2+1/9]a+(1-r)(b-c).
\]
For \(r\ge1/2\), the first bracket less \(|1-r|\) is bounded below
by \((3|1-r|/2-1/3)^2\). For \(0\le r\le1/2\) the difference is
\(1/9+r-2r^2+r^4\ge0\). This proves the desired nonnegativity.
The coefficient \(\ell^1\)-norm is \(280/9\), so the score remains
negative under perturbations of the seven values of maximum norm
strictly less than \(3/896\).

To match any six positions, first suppose a coordinate is read at
most once, at \(u\in(0,1]\) in the \(z\)-variable. Use \(u=0\)
if it is unread. Add \(z(z-u)\) to that coordinate for \(a\) or \(b\),
or subtract it for \(c\). The faster layer becomes a permutation
of \((1,2,3)\) or becomes \((1,1,2)\). At most one entry in the slower layer changes, by at most one. Both layers are admissible.

Otherwise each coordinate is read exactly twice. For \(i=a,b\)
write its two positions as \(p_i,q_i\), put
\(P_i=p_iq_i,\ S_i=p_i+q_i\), and let
\(k_a=P_b/(P_a+P_b)\), \(k_b=P_a/(P_a+P_b)\).
Add \(k_i(z-p_i)(z-q_i)\) to each of \(a,b\), leaving \(c\)
unchanged. The new layers at rates \(0,1,2\) are
\[
 (k_aP_a,k_bP_b,0),\quad
 (2-k_aS_a,2-k_bS_b,2),\quad
 (1+k_a,1+k_b,3).
\]
The first two entries of the first layer coincide.
In the second they are in \([0,2]\) and sum to at least two.
In the last they sum to three. This proves the exact six-position
completion statement. For fixed rates, every five observations fall
under the first case, whereas two distinct times per coordinate
recover both amplitudes. This proves both instance-specific minima.

\section{Simultaneous near-zeros}\label{sec:clusters}

The sign count alone does not describe how several coordinates
approach zero at a common rate. For the general lower bound we need
to know when a coordinate admits a uniformly controlled first-order
expansion. The exponents below are the observation times. They may
coalesce, diverge or do both in different groups.

\begin{lemma}\label{lem:clusters}
Let \(S\subset(0,L)\) be finite and
\[
 h_n(x)=\sum_{k=1}^r c_{nk}e^{-t_{nk}x},
 \qquad 0\le t_{n1}<\dots<t_{nr},\qquad c_{nk}\ne0.
\]
Suppose \(h_n(s)\to0\) for every \(s\in S\) and
\(|h_n(L)|\ge\eta>0\). On a subsequence there are positive integers
\(d_s\) with \(\sum_{s\in S}d_s\le r-1\).
Whenever \(d_s=1\), put \(D_n=|h_n'(s)|\). For that node there
are constants \(a,\rho,C>0\) independent of \(n\) such that eventually
\begin{equation}\label{eq:linear-scale}
 D_n\ge a,\qquad
 \sup_{|z|\le\rho/D_n}|h_n''(s+z)|\le C D_n^2.
\end{equation}
\end{lemma}

\begin{proof}
Pass to a subsequence so each consecutive exponent gap has a limit
in \([0,\infty]\). Split at infinite limits, obtaining \(G\) groups
ordered by increasing smallest exponent \(b_{ng}\), of sizes \(m_g\).
Write
\[
 h_n(x)=\sum_{g=1}^G W_{ng}(x)H_{ng}(x),\qquad
 W_{ng}(x)=C_{ng}e^{-b_{ng}x}.
\]
Normalize with \(C_{ng}>0\) so the vector of derivatives of
\(H_{ng}\) at zero, of orders \(0,\ldots,m_g-1\), has Euclidean
norm one. The unnormalized vector is nonzero by the Vandermonde
determinant on the within-group offsets
\(u_{nk}=t_{nk}-b_{ng}\).

\paragraph{Limits within a group.}
The offsets are bounded and converge. Pass to a subsequence so all
initial vectors converge. Each \(H_{ng}\) satisfies
\[
 \prod_{k\text{ in }g}(\partial_x+u_{nk})H_{ng}=0.
\]

The associated first-order constant matrices converge. Their matrix
exponentials and all fixed derivatives converge on compact sets by
the power series. Each limiting solution \(H_g\) is nonzero, since
its initial vector has norm one. It has at most \(m_g-1\) real zeros
with multiplicity, including when the limiting offsets coincide.
Indeed apply the first-order factors successively, using Rolle's
theorem with multiplicities. Immediately before the first identically
zero result one has a nonzero pure exponential.

\paragraph{Counting changes between groups.}
For each pair \(g<l\), pass to a subsequence so the crossing point
\[
 \frac{\log C_{nl}-\log C_{ng}}{b_{nl}-b_{ng}}
\]
of their weights converges on the extended real line. On each open
interval avoiding the finitely many finite limits, one group
eventually has maximum weight on every fixed compact subinterval.
The ratios of every other weight to that one tend uniformly to
zero there, since the log-ratio is linear with absolute slope
tending to infinity. The maximizing index never increases as
\(x\) increases. For a node \(s\), let \(Q_s,R_s\) be the indices
on the immediately adjacent left and right intervals. They agree
if \(s\) is not a change point. Set
\begin{equation}\label{eq:degree}
 d_s=Q_s-R_s+\sum_{g=1}^G\operatorname{ord}_s H_g ,
\end{equation}
where the order is zero at a nonzero value. The sum over the nodes is
at most \(G-1+\sum_g(m_g-1)=r-1\). A jump past one or more
intermediate groups already contributes at least two, even if those
groups dominate in shrinking intervals around the node.

\paragraph{Local form.}
Only \(Q=Q_s\) equal to \(R=R_s\) or \(R+1\) needs further study.
Choose \(\delta>0\) with \(0<s-2\delta<s+2\delta<L\),
with no other crossing limit in that closed interval.
For \(g<R\), compare weights at \(s+2\delta\). On
\(|x-s|\le\delta\) one obtains
\[
 W_{ng}(x)/W_{nR}(x)\le
 e^{-\delta(b_{nR}-b_{ng})}.
\]
Similarly for \(g>Q\) compare with \(Q\) at \(s-2\delta\).
Differentiation of a ratio up to twice costs only a power of the
corresponding exponent gap. These smaller groups can therefore
be absorbed into the two local factors without altering their
\(C^2\) limits. When \(Q=R\) absorb both sides into the same factor.

All weights are nonincreasing, and \(|h_n(L)|\ge\eta\) with the
\(H_{ng}(L)\) bounded. Consequently the maximum weight at
\(s+2\delta\) is bounded below by some \(c_0>0\).
Writing \(A=W_{nR}(s),\ b=b_{nR}\), this gives
\begin{equation}\label{eq:weight}
 A\ge c_0 e^{2\delta b}.
\end{equation}
With no change of group the dominant limit must vanish at \(s\),
since otherwise \(h_n(s)\to0\) would contradict
\eqref{eq:weight}. Hence all \(d_s\ge1\).

\paragraph{No change and \(d_s=1\).}
Now \(h_n(s+z)=A e^{-bz}U_n(z)\), where \(U_n\) is uniformly
bounded in \(C^2[-\delta,\delta]\), \(U_n'(0)\) tends to a nonzero
limit, and \(AU_n(0)=o(1)\). By \eqref{eq:weight},
\(b/A\) is bounded. Thus
\[
 D_n=A\abs{U_n'(0)-bU_n(0)}\asymp A .
\]
On \(|z|\le\rho/D_n\), for \(\rho\) sufficiently small, the
exponential is uniformly bounded. Consequently
\(|h_n''(s+z)|\le C_1 A(1+b)^2\le C_2D_n^2\) by \eqref{eq:weight}.

\paragraph{One change and \(d_s=1\).}
Here both limiting factors are nonzero at the node and
\(d=b_{nQ}-b_{nR}\to\infty\). With \(A'=W_{nQ}(s)\),
\[
 h_n(s+z)=A e^{-bz}U_n(z)+A'e^{-(b+d)z}V_n(z),
\]
where both factors are bounded in \(C^2\) and bounded away from
zero at \(z=0\). Cancellation at zero implies \(A'\asymp A\).
Differentiation gives
\[
 h_n'(s)=-b h_n(s)-d A'V_n(0)+O(A),
 \qquad D_n\asymp A d.
\]
The first term divided by \(Ad\) tends to zero by \eqref{eq:weight}.
Both exponential factors are uniformly bounded on the required
interval, and \(C_1 A(1+b+d)^2\le C_2 D_n^2\).
This proves \eqref{eq:linear-scale} in both cases.
\end{proof}

\section{Bounds from coordinate faces}\label{sec:faces}

For \(J\subseteq E\), let \(\R^J\) also denote the subspace with
zero entries off \(J\) and put \(K_J=K\cap\R^J\).
Define a family of coordinate sets by
\[
 \F=\{J\ne\varnothing:\spanR K_J=\R^J\}.
\]
A set \emph{hits} a family if it meets each member. For nonempty \(I\)
we use two hitting numbers.
\begin{itemize}
\item \(u(I)\) is the minimum size of a subset of \(I\) meeting
the support of every nonzero member of \(K^I=\cl(P_IK)\).
\item \(l(I)\) is the minimum size of a subset of \(E\) hitting
every \(J\in\F\) with \(J\cap I\ne\varnothing\).
\end{itemize}
These quantities differ both in the family to be hit and in the
available coordinates. We have \(1\le l(I)\le u(I)\le |I|\).
Indeed \(E\in\F\), and for each \(J\in\F\) a sum of elements of
\(K_J\) spanning \(\R^J\) has precisely support \(J\) by nonnegativity.
Project this sum onto \(I\) whenever \(I\cap J\ne\varnothing\).

For \(\phi=l,u\) write
\[
 W_\phi=\max_{y\in\Rp^E\setminus K}
 \min_{I:\,P_Iy\notin K^I}
       \left(N|I|+(N-1)\phi(I)\right).
\]

\begin{theorem}[Coordinate faces]\label{thm:faces}
For every full-dimensional closed convex cone \(K\subsetneq\Rp^E\),
\begin{equation}\label{eq:faces}
 Nh+N-1\le W_l\le\CE\le
 \min\{W_u,(2N-1)h-(N-1)\}.
\end{equation}
In particular \(h=2\) implies \(\CE=3N-1\).
\end{theorem}

\subsection{An upper bound by successive cancellations}
The first inequality follows from \(l(I)\ge1\).
A separating functional on at most \(h\) coordinates must have at
least one negative coefficient, since the input is nonnegative.
Proposition~\ref{prop:signed} gives the last numerical upper bound.
To obtain \(W_u\) choose a bad layer \(x_j\) and a witnessing
\(I\) of minimum price in its definition. Work in \(Q=K^I\).
Choose \(\ell\in Q^\vee\) such that
\(\inn{\ell}{P_I x_j}=-\gamma<0\), and let \(p=\1_H\) for a
minimal-size hitting set \(H\) for \(u(I)\).
On the compact slice \(B=\{x\in Q:\norm{x}_1=1\}\),
\(\inn{p}{x}\ge c>0\).

Start with the constant function \(F=\ell\), and process the nodes
\(\lambda_{j-1},\dots,\lambda_1\) in descending order.
Fix a tolerance \(\xi>0\). Suppose \(F\) is a bounded continuous
vector of finite exponential sums, and for \(x\ge0,\ b\in B\)
we have \(\inn{F(x)}{b}\ge-d\), \(d\ge0\).
At node \(s=\lambda_i\) set
\begin{equation}\label{eq:one-step}
 G(x)=F(x)-e^{-T(x-s)}F(s),\qquad
 F_{\rm new}(x)=G(x)+\xi e^{-V(x-s)}p.
\end{equation}
We can make the lower bound \(-d-\xi\) on the whole half-line
and keep the change within \(2\xi\) in maximum norm at all
\(x\ge\lambda_{i+1}\).

Indeed with \(z=x-s\ge0\), write
\[
 G(x)=(1-e^{-Tz})F(x)+e^{-Tz}\big(F(x)-F(s)\big).
\]
The first term has pairing at least \(-d\). By continuity near \(s\)
and boundedness on the rest of the right half-line, the second has
maximum norm at most \(\xi\) for large \(T\). Also require
\(e^{-T(\lambda_{i+1}-s)}\norm{F(s)}_\infty\le\xi\).
Having fixed \(T\), choose \(0<\rho<s\) so
\(\norm{G(x)}_\infty\le\xi\) on \([s-\rho,s]\), using \(G(s)=0\).
On \([0,s-\rho]\) let \(V\) be large enough that
\(\xi e^{V\rho}c\) dominates the maximum norm of \(G\).
The extra term is nonnegative on \(B\) throughout.
The value at \(s\) is now \(\xi p\).

After all steps add \((j-1)\xi\1_I\) to the constant coefficient.
The resulting function lies in \(Q^\vee\) at every rate.
The maximum norm is at most \(4j\xi\) at slower nodes, and
the difference from \(\ell\) is at most \(4j\xi\) at the target and
faster nodes. The total count is at most
\[
 |I|+(j-1)(|I|+|H|)=j|I|+(j-1)u(I).
\]

Finally multiply by \(e^{-\beta(x-\lambda_j)}\).
The actual order of choices is first \(\beta>0\) such that
\[
 (\norm{\ell}_\infty+1)\sum_{i>j}e^{-\beta(\lambda_i-\lambda_j)}
         \norm{P_Ix_i}_1<\gamma/4,
\]
then \(4j\xi<1\) small enough that
\(4j\xi\sum_{i\le j}e^{-\beta(\lambda_i-\lambda_j)}
 \norm{P_Ix_i}_1<\gamma/4\), then the successive finite choices
in \eqref{eq:one-step}. The common shift adds no readings.
The result is strictly negative on the input and proves the upper
bound.

\subsection{A restricted separation principle}\label{sec:restricted}

Weak separation can degenerate when a coordinate has many observations.
The following reduction will also be used in Section~\ref{sec:helper}.

\begin{lemma}\label{lem:restrict}
Let \(U\subseteq E\) with \(K_U\) spanning \(\R^U\), allowing
\(U=\varnothing\). Suppose \(r_e\le2N-2\) for \(e\in U\).
If the record has no finite extended explanation, there is a
nonzero test \(f\) of form \eqref{eq:sep} using at most
\(\min(r_e,N)\) times for \(e\notin U\), with
\begin{equation}\label{eq:restricted}
 f(\lambda_i)\in\bK,\qquad
 f(x)|_U\in K_U^\vee\quad(x\ge0),\qquad
 \sum_i\inn{f(\lambda_i)}{x_i}\le0 .
\end{equation}
The dual of \(K_U\) is taken \emph{within} \(\R^U\).
For \(x_i=R b\) at \(i<N\), \(R>0,\ b\in\inter K\),
one necessarily has \(f(L)\ne0\).
\end{lemma}

\begin{proof}
Restrict extra rates to amplitudes in \(K_U\), leaving all
\(K\)-amplitudes available at the input rates. Keep
\(\min(r_e,N)\) observations outside \(U\) on each coordinate.
A completion in this smaller class would match every discarded
reading by fixed-rate interpolation on those coordinates.

The restricted reading cone spans the retained reading space.
Indeed a functional annihilating the cone vanishes at every input
rate on all coordinates and at every rate on \(U\). Linear
independence on \(U\) and the zero bound for at most \(N\) terms
off \(U\) force all weights to vanish. Thus separation from its
open interior gives \eqref{eq:restricted}. If \(f(L)=0\) then
all input-node values are zero by interiority of \(b\).
On \(U\) the pointedness of \(K_U^\vee\) forces double zeros
at all positive nodes. Even if the first node were zero, the
total multiplicity would be at least \(2N-1\). Outside \(U\),
\(N\) ordinary zeros suffice. This contradicts nonzero weights.
\end{proof}

\subsection{The lower bound}

Choose \(y\) attaining \(W_l\) and put \(Y=y+\eps b\notin K\)
for fixed \(b\in\inter K\) and sufficiently small \(\eps>0\).
Use \(Y\) at the fastest rate and \(R b\) on every slower layer.
For \(N=1\) the fixed-rate lower bound already suffices.
Assume arbitrarily large \(R\) admit a certificate of cost below
\(W_l\). Extract a sequence \(R_n\to\infty\) with all counts \(r_e\)
fixed. Define
\[
 H_0=\{e:r_e\ge2N-1\},\qquad
 U=\bigcup_{\substack{J\in\F\\J\cap H_0=\varnothing}}J .
\]
The coordinate spaces of the constituent \(J\)'s are contained in
the span of \(K_U\), so this cone spans \(\R^U\).
Apply Lemma~\ref{lem:restrict}. Normalize
\(\norm{f_n(L)}_\infty=1\) and pass to a subsequence with
\(f_n(L)\to v\in\bK,\ \norm{v}_\infty=1\).
Since \(\inn{b}{z}\ge c\norm{z}_\infty\) on \(\bK\) for some
\(c>0\), we have
\begin{equation}\label{eq:smallnodes}
 \norm{f_n(\lambda_i)}_\infty=O(R_n^{-1})\quad(i<N),
 \qquad \inn{v}{Y}\le0,\qquad \inn{v}{y}<0.
\end{equation}
In particular \(I=\supp v\) satisfies \(P_Iy\notin K^I\).

Apply Lemma~\ref{lem:clusters} to each coordinate in \(I\), taking
a common subsequence and removing zero coefficients first.
Write \(d_{ei}\) for the resulting integers at nodes \(i<N\).
Then
\[
 d_{ei}\ge1,\qquad
 \sum_{i<N}(d_{ei}-1)\le r_e-N\qquad(e\in I).
\]
At each slower node let
\begin{equation}\label{eq:hitset}
 H_i=(I\cap H_0)\ \cup\
   \{e\in I\setminus H_0:d_{ei}\ge2\}\ \cup\
   \{e\notin I:r_e\ge i\}.
\end{equation}
We claim that \(H_i\) hits every \(J\in\F\) meeting \(I\).
Otherwise \(J\cap H_0=\varnothing\), since a member of \(H_0\)
outside \(I\) is included by the last clause of \eqref{eq:hitset}.
Thus \(J\subseteq U\). Every \(e\in I\cap J\) has \(d_{ei}=1\).
For \(e\in J\setminus I\) we have \(r_e<i\) and \(f_{n,e}\to0\)
uniformly on a fixed neighborhood of \(s=\lambda_i\).
Indeed for \(r_e>0\) extrapolate from the first \(r_e\) slower
nodes by \eqref{eq:ui}, padding with zero terms if needed.
The products stay bounded uniformly for target rates in
\((\lambda_{r_e},L]\), and the node values tend to zero.
The case \(r_e=0\) is automatic.

Set \(D_n=\max_{e\in I\cap J}|f_{n,e}'(s)|\).
It is bounded below by a positive constant. Extract a subsequence
so the vector of derivatives on \(I\cap J\) divided by \(D_n\)
converges to \(w\) of maximum norm one. Extend by zero on \(J\setminus I\).
By \eqref{eq:linear-scale} and Taylor's theorem, for sufficiently
small fixed \(a>0\),
\[
 f_n(s\pm a/D_n)|_J=\pm a w+O(a^2)+o_n(1).
\]
Here all Taylor constants can be chosen independent of \(a,n\)
since there are finitely many coordinates.

The displayed vectors are in \(K_J^\vee\) by restriction from \(U\).
Their distances after division by \(a\) to \(\pm w\) are at most
\(O(a)+o_n(1)/a\). First let \(n\to\infty\), then \(a\downarrow0\).
Both \(w\) and \(-w\) must belong to \(K_J^\vee\), impossible since
\(K_J\) spans \(\R^J\). This proves the claim.

Finally each \(e\in I\cap H_0\) has paid at least \(2N-1\) units,
enough for its basic \(N\) and all \(N-1\) appearances in the sets.
For each remaining \(e\in I\) the extra count is at most
\(\sum_{i<N}(d_{ei}-1)\). Each \(e\notin I\) appears at most \(r_e\)
times. Hence
\[
 \sum_e r_e\ \ge\ N|I|+\sum_{i<N}|H_i|
 \ \ge\ N|I|+(N-1)l(I)\ \ge\ W_l .
\]
This contradiction completes the proof of Theorem~\ref{thm:faces}.
\hfill\(\square\)

\begin{corollary}[Full support]\label{cor:blocks}
Suppose \(h=|E|\). If every minimal nonempty support \(J\)
of a vector in \(K\) belongs to \(\F\), and \(b\) is the minimum
size of a set meeting all these supports, then
\[
 \CE=N|E|+(N-1)b.
\]
\end{corollary}
\begin{proof}
A static vector requiring all coordinates forces the full set in
both weighted minima. Conversely the full set always suffices.
Every nonempty support contains a minimal one, and each
\(J\in\F\) is itself a support. Thus \(l(E)=u(E)=b\).
\end{proof}

For instance, partition the supply variables into \(b\) nonempty
blocks, constrain their maximum in each block to be at most twice
their minimum, and require their total to dominate one nonnegative
demand. Each block alone is a minimal support and spans its own
coordinate space. Setting all supplies to one and the demand half
a unit above their sum forces every coordinate. Any omitted supply
can be raised by one half, and an omitted demand can be set to zero.
The corollary therefore applies despite the within-block restrictions
on increasing a supply.

\section{An integer growth law}\label{sec:slope}

The preceding bounds can leave a gap proportional to \(N\).
We now determine the coefficient of \(N\) for every cone in the
model. The coefficient involves coordinate projections in two
different orders.

For nonempty \(I\subseteq E\), put
\begin{align}
 \F_K(I)
 &=\{\,\varnothing\ne J\subseteq I:
  \spanR P_J\{x\in K:x_{I\setminus J}=0\}=\R^J\,\},\label{eq:family}\\
 b_K(I)&=\min\{\abs{H}: H\subseteq I,\
                  H\cap J\ne\varnothing\text{ for every }J\in\F_K(I)\}.
                  \label{eq:bcost}
\end{align}
In \eqref{eq:family}, coordinates outside \(I\) are unrestricted
subject to membership in \(K\). A vector in the projection must
have a genuine lift with all the specified zeros.
For \(y\in\Rp^E\setminus K\) write
\[
 \mathcal W(y)=\{I\subseteq E:P_I y\notin K^I\},\qquad
 A(K)=\max_y\min_{I\in\mathcal W(y)} (|I|+b_K(I)).
\]
Here the separation condition uses the \emph{closed} projection.
Section~\ref{sec:closure} gives examples where closing the projection
also in \eqref{eq:family} would yield the wrong leading term.

\begin{theorem}[Integer growth law]\label{thm:slope}
Let \(s=|E|\), \(N\ge2\). For every prescribed positive rate list,
\begin{equation}\label{eq:growth}
 (N-1)A(K)+4-s\ \le\ \CE\ \le\ NA(K)+s-3 .
\end{equation}
In particular, uniformly in these lists and in the allowed extended
competitor class,
\[
 \lim_{N\to\infty}\frac{\CE}{N}=A(K)\in\N.
\]
If \(h=s\), then \(A(K)=s+b_K(E)\) and
\begin{equation}\label{eq:sfull}
 0\le\CE-\big[Ns+(N-1)b_K(E)\big]\le s-1-b_K(E).
\end{equation}
\end{theorem}

The dimension-dependent errors here do not control observation times
or test coefficient magnitudes. The limiting integer is a static
invariant even when the rate list changes entirely with \(N\).

\subsection{Lower bound by temporary compactification}

Fix a maximizer \(y\) and \(Y=y+\delta b\notin K\) for
\(b\in\inter K,\ \delta>0\). Put \(Y\) at \(L\) and \(R b\) on
the slower layers. Suppose there are arbitrarily large \(R\)
with a certificate shorter than the proposed lower bound.
Take \(R_n\to\infty\) with all counts \(r_e\) fixed.
For this proof we need a separator that is nonzero at \(L\)
even if a coordinate has very many readings. In place of truncating
coordinates as in Lemma~\ref{lem:restrict}, we temporarily truncate
the competing mass.

Write \(B=\{w\in K:\norm{w}_1=1\}\).
For record \(n\), allow just rates in \([0,L]\) and total amplitude
one-norm at most \(M_n=R_n^2\). The resulting set of finite readings
is compact and convex. It is the convex hull of zero and the compact
image of \([0,L]\times B\) under the single-atom reading map with
amplitudes \(M_n w\). The offending record is still outside this set.
Strictly separate and normalize its score to \(-1\), possible since
zero belongs to the set. This yields exponential sums \(f_n\)
as in \eqref{eq:sep} satisfying
\begin{align}
 \inn{f_n(L)}{Y}+R_n\sum_{i<N}\inn{f_n(\lambda_i)}{b}&=-1,
 \label{eq:mass}\\
 \inn{f_n(x)}{w}&\ge-1/M_n\quad(0\le x\le L,\ w\in B).
 \label{eq:massdual}
\end{align}
The first term on the left of \eqref{eq:mass} is at most
\(-1+(N-1)R_n\norm b_1/M_n\), eventually at most \(-1/2\).
Thus \(\norm{f_n(L)}_\infty\) is bounded away from zero.
Renormalize by that norm, continuing to write \(f_n\).
Then for \(\eps_n=O(M_n^{-1})\) we have
\(f_n(x)+\eps_n\1\in\bK\) on \([0,L]\). Passing to a subsequence,
\begin{align}
 & f_n(L)\to v\in\bK,\quad \norm v_\infty=1,\quad
       \inn{v}{Y}\le0,\quad \inn{v}{y}<0, \label{eq:targetv}\\
 & \norm{f_n(\lambda_i)}_\infty=O(1/R_n)\qquad(i<N).
 \label{eq:toosmall}
\end{align}

Indeed the nonnegative pairings of the shifted slower-node vectors
with \(b\) sum to at most
\(\norm Y_1/R_n+(N-1)\eps_n\norm b_1\). Interiority gives the norm
bound. It also gives the strict inequality in \eqref{eq:targetv}.
Let \(I_*=\supp v\), so \(I_*\in\mathcal W(y)\).
The temporary truncation only served to obtain these estimates.
We will derive a contradiction for records excluding \emph{all}
finite mixtures.

\subsection{The last interval reached by each coordinate}

Give each \(e\in I_*\) index \(a_e=N\) and endpoint \(L\).
For any other coordinate with \(r_e>0\), preselect \(r_e\)
distinct probes in every interval \((\lambda_i,\lambda_{i+1})\),
\(1\le i<N\). Pass to a common subsequence on which the absolute
values at all those probes have extended limits. Define \(a_e\)
as the largest interval index with a strictly positive limit at
some probe, taking \(a_e=0\) if none exists or if \(r_e=0\).
For \(1\le a_e<N\), fix one such probe in that last interval as
the endpoint of coordinate \(e\).

Two properties follow.
\begin{enumerate}
\item If \(a_e+1<i<N\), the functions \(f_{n,e}\) tend uniformly to
zero on a fixed neighborhood of \(\lambda_i\).
For \(r_e>0\) use the \(r_e\) probes in the preceding interval,
at all of which the values tend to zero. Equation~\eqref{eq:ui}
extrapolates uniformly to the right of those probes up to \(L\).
The empty coordinate is identically zero.
\item If \(a_e\ge1\), use Lemma~\ref{lem:clusters} up to the endpoint
just chosen, removing zero terms and taking a subsequence of fixed
term count. For \(1\le i\le\min(a_e,N-1)\) we obtain
\begin{equation}\label{eq:lastdegree}
 d_{ei}\ge1,\qquad
 \sum_{i=1}^{\min(a_e,N-1)} d_{ei}\le r_e-1 .
\end{equation}
Whenever \(d_{ei}=1\), the local bounds \eqref{eq:linear-scale}
hold for that coordinate. All subsequences may be made common
since the number of coordinates is finite.
\end{enumerate}

At each slow node define
\begin{align*}
 I_i&=\{e:r_e>0,\ a_e+1\ge i\},\\
 H_i&=\{e\in I_i:a_e+1=i\}
        \ \cup\ \{e:a_e\ge i,\ d_{ei}\ge2\}.
\end{align*}
The first clause of \(H_i\) reserves a boundary node. This is
important since decay on all fixed probes to the right need not imply
uniform decay on a two-sided neighborhood. For example
\(n^{-1}e^{-n(x-\lambda_1)}\) tends to zero at and to the right of
\(\lambda_1\), but is unbounded in the sequence on every fixed
left neighborhood. We have \(I_*\subseteq I_i\), so
\(I_i\in\mathcal W(y)\).

We claim that \(H_i\) hits every \(J\in\F_K(I_i)\).
If one were missed, all its coordinates would have \(d_{ei}=1\).
As in the proof of Theorem~\ref{thm:faces}, use
\(D_n=\max_{e\in J}|f'_{n,e}(\lambda_i)|\), pass to a subsequence
and obtain \(w\in\R^J\) of maximum norm one with
\[
 f_n(\lambda_i\pm t/D_n)|_J=\pm t w+O(t^2)+o_n(1)
\]
for every sufficiently small fixed \(t>0\). Here \(D_n\) is
bounded below, so both rates are in \([0,L]\) and in the fixed
neighborhoods of convergence off \(I_i\).
Fix any actual \(x\in K\) with \(x_{I_i\setminus J}=0\).
Test the two rates on \(x\) using the shifted dual constraint.
Components outside \(I_i\) vanish in the limit, and those in
\(I_i\setminus J\) pair with exact zeros. Letting \(n\to\infty\),
dividing by \(t\) and letting \(t\downarrow0\) gives
\(\pm\inn{w}{x_J}\ge0\).
This forces \(w=0\) by \eqref{eq:family}, a contradiction.
It is crucial to fix each lift \(x\) before taking the limit.
Approximation after projection could require lifts with unbounded
outside coordinates.

Sum the two membership counts for \(I_i,H_i\) over the slow nodes.
By \eqref{eq:lastdegree} a coordinate of \(I_*\) contributes at most
\(r_e-1\). A measured coordinate outside \(I_*\) contributes at most
\(r_e-1\) up through \(a_e\) and at most two at its boundary.
This holds also when \(a_e=0,\ r_e>0\), since \(2\le r_e+1\).
An unmeasured coordinate contributes zero. Therefore
\[
 \sum_e r_e
 \ge\sum_{i<N}(|I_i|+|H_i|)+2|I_*|-s
 \ge (N-1)A(K)+4-s .
\]
This proves the lower bound.

\subsection{A sequence of conditional linear relations}

For the upper bound, fix a bad layer \(x_j\), a set
\(I\in\mathcal W(x_j)\), and a strict separating functional
\(\ell\) supported in \(I\). Add a sufficiently small positive
multiple of \(\1_I\) so that \(\ell\) is strictly positive on
every nonzero member of \(P_IK\) while retaining the strict violation.
Write \(p=|I|,\ b_I=b_K(I)\). We shall prove the finer price
\begin{equation}\label{eq:flagcost}
 jp+(j-2)b_I+p-1+(s-p)=j(p+b_I)+s-1-2b_I
             \quad(j\ge2).
\end{equation}
For \(j=1\), a sufficiently late observation of the support suffices.
Throughout the construction we work on the full compact slice
\(B=\{x\in K:\norm{x}_1=1\}\), even if we only use some coordinates
of the test.

Let \(G_0\subset I\) realize \(b_I\).
This is a proper subset of \(I\). Otherwise each coordinate
singleton must lie in \(\F_K(I)\), and \(P_I K\) contains all the
coordinate axes, precluding a witness. Decompose \(I\setminus G_0\)
into groups \(G_1,\ldots,G_d\) successively. At step \(k\) put
\[
 B_k=\{x\in B:x_{G_i}=0\text{ for }0\le i<k\},
 \qquad J=I\setminus\bigcup_{i<k}G_i .
\]
Thus \(B_0=B\).

If an unassigned coordinate vanishes identically on \(B_k\), take
one such coordinate as \(G_k\), called a zero group. Otherwise
\(J\notin\F_K(I)\) provides a nonzero linear relation on \(P_J B_k\).
Let \(G_k\) be its support, with coefficient vector \(b^k\).
The coefficients have both signs, since each coordinate takes positive
values somewhere on \(B_k\) and all coordinates are nonnegative.
We have
\begin{equation}\label{eq:rel}
 \inn{b^k}{x_{G_k}}=0\qquad(x\in B_k).
\end{equation}
Continue until all of \(I\) is assigned. The last slice \(B_{d+1}\)
can contain points supported outside \(I\). The remaining test on that
slice is empty and has value zero. No closedness of \(P_I K\) is needed.

\subsection{Changing the rates within a group}

On a group with relation \(b=b^k\), call a vector \(c\)
\emph{admissible for the relation} if it has no zero entries and
one of the two orientations of the relation, still denoted \(b\),
satisfies
\begin{equation}\label{eq:ordering}
 \operatorname{sgn} c_e=\operatorname{sgn} b_e,\qquad
 A_+=\min_{b_e>0}\frac{c_e}{b_e}>
 A_-=\max_{b_e<0}\frac{c_e}{b_e}>0 .
\end{equation}
This is a condition we will construct, and it can fail for a given
nonzero vector. On a zero group all vectors are allowed.
Set \(\tau_e=b_e/c_e\) on a relation group and \(\tau_e=1\)
on a zero group. Define for \(y\in\R\)
\[
 (\Phi_c(y))_e=c_e(1-e^{-\tau_e y}),\qquad \Phi_c(+\infty)=c.
\]

\begin{lemma}\label{lem:flip}
Let \(k\ge1\) and let \(c\) be admissible for the current group,
using an orientation satisfying \eqref{eq:ordering} on relation groups.
For \(x\in B_k\), the pairing of \(\Phi_c(y)\) with \(x_{G_k}\)
is nonnegative for every real \(y\). On a relation group its
lower bound for \(y\to-\infty\) is
\(M_y\norm{x_{G_k}}_1\) with \(M_y\to+\infty\).
For any bounded vector \(a(T)\) and fixed \(z>0\),
\[
 \widetilde c_e(T)=a_e(T)-c_e e^{\tau_e Tz}
\]
is eventually admissible for the reversed relation, and its pairing
has the same type of diverging lower bound. The latter assertions
are automatic on a zero group since \(x_{G_k}=0\) there.
\end{lemma}

\begin{proof}
Write \(D=\sum_{b_e>0}b_e x_e=\sum_{b_e<0}|b_e|x_e\) and
\(g_y(a)=a(1-e^{-y/a})\) for \(a>0\).
For \(y\ne0\),
\(g_y'(a)=1-(1+y/a)e^{-y/a}>0\).
Thus
\[
 \inn{\Phi_c(y)}{x_{G_k}}\ge
 D\big(g_y(A_+)-g_y(A_-)\big),\qquad
 D\ge\tfrac12\min_e|b_e|\,\norm{x_{G_k}}_1.
\]
The difference in parentheses tends to infinity as
\(y\to-\infty\). For \(\widetilde c\) the signs reverse.
The smallest rate among the old negative coefficients exceeds the
largest among the old positive ones by \eqref{eq:ordering}.
The new minimum positive-side ratio minus the maximum negative-side
ratio therefore tends to infinity in the reversed orientation.
Apply \eqref{eq:rel} again.
\end{proof}

\subsection{A uniform condition at a node}

Fix \(\xi>0\). At any node still to be processed, write a value as
\(c=(c^0,\ldots,c^d)\) on the ordered groups.
We require positive entries on \(G_0\), admissibility on each
remaining group, and one compact family of inequalities.
Set \(\Phi_{c^0}(y)=c^0(1-e^{-y})\) and define compact sets
of suffix vectors by
\begin{align*}
 \mathcal P_{d+1}&=\{\text{empty vector}\},\\
 \mathcal P_k&=\{(\Phi_{c^k}(y),0,\ldots,0):0\le y\le+\infty\}
     \ \cup\ \{(c^k,p'):p'\in\mathcal P_{k+1}\}.
\end{align*}
The condition is
\begin{equation}\label{eq:reserve}
 \inn{p'}{x_{\ge k}}\ge -(d+1-k)\xi\qquad
   (x\in B_k,\ p'\in\mathcal P_k,\ 0\le k\le d+1),
\end{equation}
where \(x_{\ge k}\) denotes the coordinates in groups \(G_k\) through
\(G_d\).

The condition can be imposed from the last group to the first.
The first part of \(\mathcal P_k\) already has nonnegative pairing.
Suppose the suffix from \(k+1\) onward satisfies \eqref{eq:reserve}
and is fixed. It suffices that the current group pair on \(B_k\)
at least as \(M\norm{x_{G_k}}_1\) for sufficiently large \(M\).
Otherwise a sequence violating the second part with \(M\to\infty\)
has, by compactness, a subsequence with limiting \(x\in B_k\) and
a limiting suffix vector. Since the suffix is bounded,
\(x_{G_k}=0\) at the limit. Thus \(x\in B_{k+1}\), and its suffix
satisfies the stronger bound with a margin of \(\xi\), a contradiction.
For a zero group this holds without adjustment. For \(G_0\) it suffices
to make the smallest entry large. No quantitative relation between
distance to a coordinate face and the norms of the small entries
is assumed.

\subsection{First cancellation}

Let \(s_0=\lambda_{j-1},\ z=x-s_0\) and start with
\begin{equation}\label{eq:first}
 F(x)=(1-e^{-Tz})\ell .
\end{equation}
Choose \(T>0\) so the maximum norm of \(F-\ell\) is at most \(\xi\)
at \(x\ge\lambda_j\). On \(z\ge0\) this initial test lies in \(\bK\).
In reverse order \(k=d,d-1,\ldots,0\) add terms as follows.
\begin{itemize}
\item Zero groups receive no extra term.
\item On a relation group orient the relation as described below.
On its negative side leave entries with \(\ell_e>0\) unchanged.
To the other negative-side entries add \(-\xi e^{-V^-z}\).
Choose \(V^->T\) large enough for all entries on this side to be
negative at every remaining slower node.
On the positive side add \(\xi e^{-V^+z}\).
\item Add \(\xi e^{-V^+z}\) on all of \(G_0\).
\end{itemize}
Each group uses its own parameters. At each slower node \(z<0\),
the negative entries of a relation group have already been fixed
when the positive entries are increased to infinity. Thus
\eqref{eq:ordering} and the diverging lower bound required for
\eqref{eq:reserve} hold for large \(V^+\).
There are only finitely many such nodes.

Simultaneously ensure at each step the suffix inequality
\begin{equation}\label{eq:left}
 \inn{F_{\ge k}(x)}{w_{\ge k}}\ge-2(d+1-k)\xi
 \qquad(0\le x\le s_0,\ w\in B_k).
\end{equation}
After fixing the negative terms, suppose a sequence \(V^+\to\infty\)
still has violations. Extract limits of \(z,w\). If \(z\to0\),
the negative parts in the current group are at most
\(\xi+o(1)\) entrywise. The already fixed suffix also has entries
of absolute value at most \(\xi\) at \(z=0\). This contradicts a
violation since \(\norm w_1=1\). If the limiting \(z\) is negative,
the positive-side entries grow uniformly without bound while
the negative-side entries stay bounded. The exact balance
\eqref{eq:rel} forces a diverging lower bound times the current
group mass. For \(G_0\) all entries grow. As before, the limiting
\(w\) must lie in \(B_{k+1}\), contradicting the stronger suffix
inequality. Zero groups just inherit it. These choices therefore
hold together with the node conditions.

On the right the added vector has maximum norm at most \(\xi\).
At \(s_0\) the entire resulting vector has maximum norm at most
\(\xi\). The first cancellation has used at most \(3p-1\) positions,
including a constant position for each coordinate in \(I\).
Indeed if there is no zero group, \(B_1\) contains a point with
some nonzero projection onto \(I\setminus G_0\). Strict positivity
of \(\ell\) on such a projection implies \(\ell_e>0\) for at least
one \(e\notin G_0\) in \(I\). Orient that group's relation in advance
so this coordinate is on the negative side. Its third term is
unnecessary. If a zero group exists the same saving already holds.

\subsection{Each subsequent cancellation}

Suppose the current \(F\) has pairing at least \(-D\) on \(B\)
for all rates and the remaining slower nodes satisfy the conditions
of \eqref{eq:reserve}. Take the largest of them \(s_1>0\), put
\(z=x-s_1\) and \(c=F(s_1)|_I\).

Use
\[
 F'_e(x)=
 \begin{cases}
 F_e(x)-c_e e^{-\tau_e T_k z},&e\in G_k,\ k\ge1,\\
 F_e(x)-c_e e^{-T_0 z}+\xi e^{-Vz},&e\in G_0.
 \end{cases}
\]
Write \(F'\) for the updated test.
It equals \(\xi\1_{G_0}\) at \(s_1\).
Choose \(0<\rho<s_1\) with no other original node in the closed
neighborhood and \(\norm{F(x)|_I-c}_\infty\le\xi\) for \(|z|\le\rho\).

\paragraph{Right half.}
If the old value is frozen at \(c\), then apart from the final
nonnegative term the groups are
\[
 \big(\Phi_{c^0}(T_0z),\dots,\Phi_{c^d}(T_dz)\big).
\]
Choose \(0<\eta<M\) so every group is within \(\xi\) of zero
for parameters in \([0,\eta]\) and within \(\xi\) of its full
value for parameters at least \(M\). This is possible for the
finitely many fixed functions. Require \(T_k/T_{k+1}>M/\eta\).
Then for every \(z\ge0\) at most one group is in the intermediate
range. Earlier groups are close to their full values and later ones
to zero. If no group is intermediate, the full prefix followed by
zeros is also in \(\mathcal P_0\). Thus the frozen vector has
maximum-norm distance at most \(\xi\) from \(\mathcal P_0\).
By \eqref{eq:reserve} and the freezing error, the pairing is at
least \(-(d+3)\xi\) for \(0\le z\le\rho\).
For \(z\ge\rho\) require each subtracted term to be of absolute value
at most \(\xi\). The pairing is then at least \(-D-\xi\)
and the change in any entry is at most \(2\xi\).

\paragraph{Left half.}
Take \(T_d,T_{d-1},\ldots,T_1\) large in that order.
The right-half requirements are only lower bounds at each step.
At each subsequent slower node \(z<0\), Lemma~\ref{lem:flip}
ensures that a relation group becomes admissible in the opposite
orientation and provides as large a lower bound as required for
\eqref{eq:reserve}.

We can impose \eqref{eq:left} with \(s_1\) in place of \(s_0\) at
the same time. If a sequence of violations persists as \(T_k\to\infty\),
extract a limiting \(z,w\). If \(z\to0\), the current group equals
\(\Phi_{c^k}(T_kz)+o(1)\), with nonnegative pairing on \(B_k\)
up to the error. The fixed later groups vanish at \(z=0\). If the limit
of \(z\) is negative, the lower bound of Lemma~\ref{lem:flip} diverges
times the current mass. The old bounded entries on this compact interval
contribute at worst a fixed multiple of that mass. Thus the limiting
vector lies in \(B_{k+1}\), contradicting the suffix inequality there.
For a zero group no choice is needed for this inequality.
Finally take \(T_0\) large to meet the right-half requirements,
then increase \(V\). When \(z\to0\), the contribution from \(G_0\)
before its last positive term tends to zero, since \(T_0\) is now fixed.
Away from zero on the left all its entries tend uniformly to infinity.
This proves both the left inequality and the conditions at remaining
nodes.

Each update costs \(p+b_I\) positions, increases the global loss
bound by at most \((2d+4)\xi\), and changes already processed nodes
and the target and faster region by at most \(2\xi\).
After all \(j-1\) cancellations add \(j(2d+4)\xi\1_E\) to the
constant coefficient. This uses at most \(s-p\) new positions,
one on each coordinate outside \(I\). It ensures nonnegativity
on the \emph{full} cone, including where a projection has failed to
be closed. All slower-node values and the errors from \(\ell\)
at the target and faster nodes have maximum norm at most
\(A_0\xi\), where \(A_0=j(2d+8)\).
Extend \(\ell\) by zero off \(I\) and let
\(\gamma=-\inn{\ell}{x_j}>0\).
First choose a common time shift \(\beta>0\), then \(\xi>0\), with
\begin{align*}
 (\norm\ell_\infty+1)\sum_{i>j}e^{-\beta(\lambda_i-\lambda_j)}
                    \norm{x_i}_1&<\gamma/4,\\
 A_0\xi\sum_{i\le j}e^{-\beta(\lambda_i-\lambda_j)}
                    \norm{x_i}_1&<\gamma/4,\qquad A_0\xi<1.
\end{align*}
These are the full input norms, so even the compensation off \(I\)
is covered. Perform the construction and multiply by
\(e^{-\beta(x-\lambda_j)}\). The score is strictly negative.
This proves \eqref{eq:flagcost}.

Minimizing \(p+b_I\) and using \(b_I\ge1\) gives the upper bound
of \eqref{eq:growth}. When \(h=s\) choose \(I=E\) for the upper
bound, and use \(l(E)=b_K(E)\) in Theorem~\ref{thm:faces} for
the lower bound. This yields \eqref{eq:sfull} and completes the
proof of Theorem~\ref{thm:slope}.\hfill\(\square\)

\section{The cost of taking the reading closure}\label{sec:closure}

Write \(C^{\rm fin},C^{\rm int},C^{\rm cl}\) for the extended costs
when competing readings are those of finite mixtures, integrable
mixtures, or their closure on every chosen finite set.
As observed in Section~\ref{sec:static}, the first two classes
agree on each finite set. By Theorem~\ref{thm:slope} the third has
the same leading coefficient for fixed \(K\). Their exact worst
costs can differ by arbitrarily large amounts as the dimension grows.

\begin{proposition}\label{prop:gap}
For every cone in the model,
\[
 0\le C^{\rm cl}-C^{\rm fin}\le u(E)\le s-1 .
\]
\end{proposition}
\begin{proof}
Choose \(H\) hitting the support of every nonzero vector of \(K\),
with \(|H|=u(E)\). By compactness,
\(\sum_{e\in H}w_e\ge\kappa\norm{w}_1\) on \(K\) for some
\(\kappa>0\). One coordinate axis is absent from \(K\).
All remaining coordinates therefore constitute such a hitting set.

Fix a bad signal \(D\) and a number \(\delta>0\). The signal
\(D_\delta(t)=D(t+\delta)\) is bad because the amplitudes are
scaled by strictly positive factors. Choose a finite-mixture
certificate of size at most \(C^{\rm fin}\) for \(D_\delta\).
Use the same positions on \(D\) with all times increased by
\(\delta\), and add readings at time zero on \(H\).

Any sequence of approximating finite mixtures has uniformly bounded
total mass by the added readings. Reduce each mixture by conic
Carathéodory to at most as many atoms as readings, retaining the bound
because the added readings are preserved. After padding by zeros
and passing to a subsequence, each amplitude converges in \(K\)
and each rate converges in \([0,\infty]\).
Infinite limiting rates contribute zero at all the shifted positions.
For each finite limiting rate \(\mu\) multiply its limiting amplitude
by \(e^{-\mu\delta}\). This gives a finite exact explanation of the
original certificate for \(D_\delta\), a contradiction.
The shift is crucial since an escaping atom can affect a time-zero
reading. We used the worst cost for the shifted record.
\end{proof}

\subsection{An exact family}

Take \(p\ge3\), with variables \(a,b_1,\ldots,b_{p-1},c\)
and \(q_i\) auxiliary coordinates \(d_{ih}\) for each \(i<p\).
Set \(D_i=\sum_{h=1}^{q_i}d_{ih}\) and assume
\(1\le q_i\le\lfloor (p-1)/2\rfloor\).
Define \(K_{p,\boldsymbol q}\) in the nonnegative orthant by
\begin{equation}\label{eq:examplecone}
 c\le a+\sum_{i=1}^{p-1}b_i,\qquad b_i^2\le aD_i\quad(1\le i<p).
\end{equation}
These are closed convex constraints, by the two-by-two positive
semidefinite test, and a strictly feasible positive point exists.
Let \(Q_N=\sum_{i=1}^{p-1}\min(q_i,N-1)\).

\begin{theorem}\label{thm:gap}
For \(N\ge2\),
\[
 C^{\rm fin}=C^{\rm int}=(p+2)N+1,\qquad
 C^{\rm cl}=(p+2)N-1+Q_N .
\]
The fixed-rate cost is \((p+1)N\). For \(N=1\) all costs equal \(p+1\).
\end{theorem}

\begin{proof}
Call \(a,b_1,\ldots,b_{p-1},c\) the main coordinates.
If a quadratic constraint fails, Proposition~\ref{prop:signed}
or Theorem~\ref{thm:oriented} on its coordinates gives a strict
certificate of size at most
\[
 (q_i+1)(2N-1)+N\le(p+2)N .
\]
Thus we need only construct the two upper bounds for a violation
of the first inequality.

\paragraph{Exact upper bound.}
Read \(a\) at \(0,\tau,\ldots,2N\tau\) for any \(\tau>0\).
These \(2N+1\) values determine the integral against the
\(a\)-coordinate measure of
\[
 \prod_{i=1}^N(e^{-\tau x}-e^{-\tau\lambda_i})^2 .
\]
Its value is zero on the input. Any exact explanation is therefore
supported, in coordinate \(a\), on the prescribed rates.
Since \(a=0\) in a legal atom forces all \(b_i,c\) to vanish,
all main coordinates must be supported on the prescribed rate set. Reading \(b_i,c\)
at \(N\) distinct times each now recovers their amplitudes, and the comparison
fails. This costs \(2N+1+pN\) positions.

\paragraph{Upper bound excluding the closure.}
Let \(J=\{i:q_i\le N-1\}\), and write
\[
 A=a+\sum_{i\notin J}b_i,\qquad
 B'=\sum_{i\in J}b_i,\qquad D=\sum_{i\in J}D_i .
\]
In this proof \(A,B',D\) are linear forms in a single layer.
Every legal layer satisfies \(c\le A+B'\) and \((B')^2\le |J|AD\).
For a violation at \(j\), use \eqref{eq:filter}.
For fixed \(t,\eps>0\) and sufficiently large \(T\),
\(H=P_T^2+\eps\) satisfies
\[
 H\ge P_t \quad\text{everywhere},\qquad H\ge |J|P_t^2/(4\eps)\quad\text{where }P_t<0.
\]
Indeed near the slower nodes both right sides may be made at most
\(\eps\). Away from these neighborhoods and left of the last such
node, \(P_T^2\) diverges uniformly. On its right, away from the
nodes, \(P_T^2\) tends uniformly to one and \(P_t\in[0,1]\).
For \(j=1\) the assertion is immediate.
For every legal atom we obtain
\begin{equation}\label{eq:closuretest}
 e^{-\beta(x-\lambda_j)}
       [H(x)A+P_t(x)(B'-c)+\eps D]\ge0.
\end{equation}
For \(P_t\ge0\) this follows from the first constraint.
For \(P_t<0\), use \(HA+\eps D\ge2\sqrt{H\eps AD}\ge |P_t|B'\).

Put \(\gamma=c_j-A_j-B'_j>0\). First choose \(\beta\) to reduce
the faster contributions, bounded using \(2A+B'+c+D\), below
\(\gamma/4\). Make \((1-P_t(\lambda_j))|B'_j-c_j|<\gamma/4\)
by increasing \(t\). Then take \(0<\eps\le1\) so
\(\eps\sum_{i\le j} e^{\beta(\lambda_j-\lambda_i)}(A_i+D(x_i))\)
is below \(\gamma/4\), and finally choose \(T\).
The score is strictly negative. The count is at most
\[
 (2N-1)+N+\sum_{i<p}\min(N+q_i,2N-1)
       =(p+2)N-1+Q_N .
\]

\paragraph{One input for both lower bounds.}
At the fastest rate put
\[
 Y:\quad a=b_i=1,\qquad c=p+1,\qquad d_{ih}=5 .
\]
Raising any one supply \(a,b_i\) or lowering \(c\) by
\(\Delta=11/10\) gives an interior point. Indeed
\((1+\Delta)^2<5\). This forces all \(p+1\) main coordinates
in any static certificate. All defining inequalities have support
at most \(p+1\), so Theorem~\ref{thm:grid} proves the fixed-rate
claim. At \(N=1\) read one violated support at time zero for the
extended upper bound.

For \(N\ge2\) put \(R b_0\) at the slower rates for a fixed
\(b_0\in\inter K_{p,\boldsymbol q}\).
Fix two lists of rates before the observations are chosen.
The long list has \(2N+1\) entries in the order
\[
 0<\mu_1<\lambda_1<\cdots<\mu_N<\lambda_N<\mu_{N+1}.
\]
The short list omits \(\mu_N,\mu_{N+1}\).
In each list the correction with top coefficient one and one fewer
zeros than terms has strictly positive coefficients on the extra
rates, by \eqref{eq:ui}. On the short list its top coefficient is
on \(\lambda_N\). On the long list all original coefficients are
negative. Let \(M\ge1\) bound the absolute coefficients on both
lists and on the original rate list, uniformly over all choices of
the zeros. Pick \(R\) large enough that the maximum-norm ball
of radius \(2\Delta M\) at each slower amplitude lies in the cone.
Pick \(0<\theta<1\) small enough that balls of radius \(\theta M\)
about the finitely many single-coordinate repairs of \(Y\) also
lie in the cone.

If any main coordinate has fewer than \(N\) readings, an original-list
correction implements the corresponding repair exactly.
If \(a\) has at most \(2N-2\) readings, add \(\Delta\) times the
short-list correction to it. This is also exact, since the new
layers lie on the \(a\)-axis. Hence assume
\(r_a\ge2N-1,\ r_{b_i},r_c\ge N\).

If the count is less than \((p+2)N-1+Q_N\), some group obeys
\[
 r_{b_i}+\sum_h r_{d_{ih}}<N+\min(q_i,N-1).
\]
In particular \(r_{b_i}\le2N-2\) and some \(d_{ih}\) is unread.
Add \(\Delta\) times the short correction on \(b_i\).
All original layers are now legal. The extra rates of the short
list carry positive \(b_i\) masses \(B_l\).
At each such rate put \(a=\eta,\ d_{ih}=B_l^2/\eta\) with all other
coordinates zero apart from \(b_i\). This is legal for every
\(\eta>0\). Only the measured values on \(a\) can change, by at most
\((N-1)\eta\). Taking \(\eta\downarrow0\) proves the lower bound for
the reading closure. No upper bound on \(r_a\) was used in this step.

If the count is at most \((p+2)N\), the preceding argument applies
since \(Q_N\ge p-1\ge2\), and \(r_a\le2N\).
Instead of the small masses \(\eta\), add \(\theta\) times the long
correction on \(a\). It preserves every reading on this coordinate.
Each extra rate now has strictly positive \(a\)-mass \(A_l\).
At the rates carrying \(B_l>0\) put \(d_{ih}=B_l^2/A_l\).
The other new rates require only \(a\)-mass. The margins at original
layers absorb the additional change. This gives a finite exact
explanation, proving the remaining lower bound.
\end{proof}

\paragraph{Which projection matters?}
On the main coordinates the true projected cone has the property that
\(a=0\) forces all entries to vanish. Its number \(b_K(I)\) is one.
The closed projection admits all \(p\) supply axes.
Thus the actual static price for the first constraint is \(p+2\).
The quadratic constraints cost at most \(2q_i+3\le p+2\) since
\(a,d_{ih}\) hit every nonzero projected support on their coordinates
together with \(b_i\). The vector \(Y\) requires all main coordinates.
Hence \(A(K_{p,\boldsymbol q})=p+2\).

If the projection were closed first in \eqref{eq:family}, then for
every witness set for \(Y\), the closed projection would contain
at least \(p\) axes. It contains the \(a\)-axis.
In group \(i\), including all the auxiliary coordinates makes all
their axes available. Omitting even one of them allows the \(b_i\)-axis
in the closure by taking \(a\downarrow0\) and the omitted coordinate
to infinity. The erroneous static minimum for \(Y\) would therefore
be \(2p+1\), attained by the main coordinates alone.

\begin{corollary}\label{cor:gap}
Let \(G_N(s)\) denote the supremum of \(C^{\rm cl}-C^{\rm fin}\)
over all cones in dimension \(s\) and all lists of \(N\) distinct
positive rates. For every fixed \(N\ge2\),
\[
 (1-1/N)s-O_N(1)\le G_N(s)\le s-1.
\]
Moreover \(\lim_{s\to\infty}s^{-1}\sup_{N\ge2}G_N(s)=1\).
\end{corollary}
\begin{proof}
Let \(s_0=2\lfloor s/2\rfloor\) and assume \(s_0\ge2N(N-1)+2\).
Use \(p=1+\lceil(s_0-2)/N\rceil\) and \(q=s_0-p-1\).
Evenness gives \(p\le s_0/2\), so
\(p-1\le q\le(p-1)(N-1)\). Also \(p-1\ge2(N-1)\).
Split \(q\) into \(p-1\) positive parts \(q_i\le N-1\).
The gap is \(q-2=s_0-p-3\).
For odd \(s\) append an independent nonnegative coordinate.
Projecting away that coordinate and, conversely, adding its input
spectrum to each completion preserves both costs.
For growing \(N\) it already suffices to take the limit inferior in
\(s\) for each fixed \(N\), then let \(N\) grow.
Alternatively, for sufficiently large \(s\) take
\(p=\lceil\sqrt{2s}\rceil+2\),
\(N=\lceil\sqrt{s}\rceil\). Then
\[
 p-1\le s-p-1\le(p-1)\lfloor(p-1)/2\rfloor,\qquad
 \lfloor(p-1)/2\rfloor\le N-1 .
\]
Splitting the same total into \(p-1\) parts up to this smaller bound
gives a gap at least \(s-\sqrt{2s}-6\).
The upper bounds follow from Proposition~\ref{prop:gap}.
\end{proof}

\begin{proposition}\label{prop:fixedgap}
For every \(N\ge2\),
\[
 G_N(s)\le\left\lfloor\frac{(2N-3)s-2}{2N-2}\right\rfloor .
\]
In particular \(\lfloor s/2\rfloor-3\le G_2(s)\le
\lfloor s/2\rfloor-1\) for \(s\ge6\).
\end{proposition}
\begin{proof}
Fix a cone and rate list, abbreviate \(C=C^{\rm fin}\),
\(D=C^{\rm cl}\), \(g=D-C\), and assume \(g>0\).
Choose a record \(X\) needing \(D\) readings to exclude the closure.
Fix any bad layer \(y=x_j\) and put \(Y=y+\delta b\notin K\)
with \(b\in\inter K\) and \(\delta>0\). Form separate inputs
with \(Y\) at rate \(\lambda_j\) and \(R b\) at \emph{all} other
rates. For \(R\to\infty\) take certificates against finite mixtures
of sizes at most \(C\), on a subsequence with fixed counts \(r_e\)
and total count \(r\le C\).

At least one \(r_e\) is at least \(2N+1\). Otherwise weak separation
as in Lemma~\ref{lem:weak} gives tests in the dual on the whole
half-line. A zero at \(\lambda_j\) would force all \(N\) nodes to
be double zeros, impossible with at most \(2N\) terms.
Normalize to maximum norm one at \(\lambda_j\).
Every other node then has norm \(O(1/R)\).
The score on \(y\) at \(\lambda_j\) is bounded above by
\(-\delta c\), where
\(c=\min\{\inn{b}{z}:z\in\bK,\ \norm z_\infty=1\}>0\).
The same test would be strictly negative on the original input
\(X\) for large \(R\). This would refute its closure with at most
\(C\) readings, a contradiction.

Now use \eqref{eq:mass}--\eqref{eq:toosmall} with target
\(\lambda_j\) instead of \(L\), retaining the full compact rate
interval \([0,L]\). In the score equation the sum is now over
all \(i\ne j\). We get approximate dual tests with a limit
\(v\) at \(\lambda_j\) strictly negative on \(y\), vanishing
limits at all other nodes and a uniform lower bound \(-o(1)\)
on the unit slice. Put \(P=\{e:v_e>0\}, Q=\{e:v_e<0\}\).

Proposition~\ref{prop:signed} gives
\(D\le B=(2j-1)|P|+j|Q|\). If \(j=1\) this is at most \(r\),
so \(j\ge2\).

Choose common high points for all coordinates of \(P\cup Q\)
before each of the \(j-1\) slower nodes, using more than \(r\)
fixed probes per interval and Lemma~\ref{lem:probes}.
Append the target. Let \(m_e\) count adjacent changes of sign on
these \(j\) high points. Lemma~\ref{lem:sign} gives
\(r_e\ge2j-1-m_e\ge j\) on \(P\cup Q\).
One coordinate has at least \(2N+1\) readings, hence exceeds its
assigned lower charge by at least two whether it belongs to \(P\),
to \(Q\), or to neither. Therefore
\[
 r\ge B-\sum_{e\in P}m_e+2,\qquad
 \sum_{e\in P}m_e\ge g+2.
\]
At any common high point the negative coordinates in \(P\)
cannot support any nonzero vector in \(K\). Such a vector normalized
to the unit slice would have pairing bounded above by a fixed negative
constant, contradicting the uniform lower bound. Their complement
therefore hits every nonzero support. At most \(s-u(E)\) coordinates
of \(P\) are negative there. Each change has one negative endpoint.
The first high point can contribute only once, the last contributes
nothing, and the \(j-2\) others can each contribute twice. Consequently
\[
 g+2\le (2j-3)(s-u(E))\le(2N-3)(s-u(E)).
\]
Combine this with \(g\le u(E)\) from Proposition~\ref{prop:gap}.
For the two-layer lower bound use Theorem~\ref{thm:gap} with
\(p=\lfloor s/2\rfloor\) and all \(q_i=1\). When \(s\) is odd,
add a free nonnegative coordinate. Projection and independent
completion by its own input amplitudes leave both costs unchanged.
\end{proof}

\section{A jump in three coordinates}\label{sec:jump}

Consider the family
\[
 K_m=\{(a,b,c)\ge0:a\le b+c,\ |b-c|\le ma\},
 \qquad m\ge1.
\]
At \(m=1\) this is the triangle cone.
For \(m>1\) the face \(a=0\) is the ray generated by \((0,1,1)\).
The other two coordinate planes meet \(K_m\) in full-dimensional
cones within the planes. There are no coordinate rays.
The vector \((3,1,1)\) can be repaired by changing any one entry
to two. Thus for \(m>1\) we have \(h=3,\ l(E)=1,\ u(E)=2\).

\begin{theorem}\label{thm:jump}
For every \(m>1\) and \(N\ge2\),
\(\CE(K_m)=4N\).
For \(N=1\) the cost is three. For \(N\ge3\) both bounds
\(W_l=4N-1\) and \(W_u=5N-2\) are strict.
\end{theorem}
\begin{proof}
The upper bound is \eqref{eq:sfull}. The single-layer case follows
from the static cost. To prove the remaining lower bound, use
\(y=(3,1,1)\), \(b_0=(1,1,1)\) and \(Y=y+\eps b_0\) with
\(0<\eps<1\). Take the top layer \(Y\) and all slower layers
\(R b_0\). If any column has fewer than \(N\) readings, the
single-coordinate repair of \(y\) followed by adding \(\eps b_0\)
and the uniform interpolation correction give a finite explanation
for sufficiently large \(R\).

Suppose arbitrarily large \(R\) still admit certificates with at most
\(4N-1\) readings. Pass to a sequence of fixed counts. Each coordinate
then has at least \(N\) and at most \(2N-1\) readings.
Apply Lemma~\ref{lem:weak} on the full cone without restricting the
extra rates. If \(f(L)=0\), every component would have double zeros
at all \(N\) positive nodes, impossible for any nonzero component.
Normalize at \(L\) and take a subsequence as in
\eqref{eq:smallnodes}. The limit \(v\) has \(\inn{v}{y}<0\).
Since all permutations of \((0,1,1)\) lie in \(K_m\), all pairwise
sums of \(v\) are nonnegative. Thus \(v_a<0\) and \(v_b,v_c>0\).

Apply Lemma~\ref{lem:clusters} to all three coordinates.
At every slower node the coordinates with \(d_{ei}\ge2\) must hit
both \(\{a,b\}\) and \(\{a,c\}\). Otherwise apply the two-sided
Taylor argument of Theorem~\ref{thm:faces} in the missed coordinate
plane, whose cone spans that plane. The entire budget for such
incidences is at most \(4N-1-3N=N-1\).
Thus exactly one coordinate is charged at each of the \(N-1\)
slower nodes. It must always be \(a\).
The counts are forced to be \(2N-1,N,N\) on \(a,b,c\), respectively.

By Lemma~\ref{lem:probes} choose in every earlier interval a common
high point for the last two coordinates, with \(L\) appended.
The values at the slower nodes tend to zero. Since the last two coordinates have
only \(N\) terms each, Lemma~\ref{lem:sign} forces signs to alternate
in both coordinates. They end positive, so both are negative at the
preceding high point. This contradicts nonnegativity on the ray
\((0,1,1)\).
\end{proof}

The static support size, the asymptotic coefficient, and the list of
nonzero supports are the same at \(m=1\) and \(m>1\). It is the
constant term that changes. The full-dimensionality of the two
coordinate faces forces a unique allocation at the lower price,
which fails on the remaining ray.

\section{Comparing totals on a partial order}\label{sec:helper}

Let \(P\) be a finite partially ordered set with at least one
comparable pair. Each vertex \(v\) has its own block of \(n_v\ge1\)
nonnegative variables, and \(X_v\) denotes their sum.
The cone \(K(P)\) imposes \(X_u\le X_v\) whenever \(u<v\).
It is enough to impose the covers \(u\lessdot v\), where there is
no vertex strictly between the two. A linear extension supplies
strictly increasing positive totals, so the cone is full-dimensional.
We will see that the best price for testing one such comparison can
depend on blocks arbitrarily far above it.

For a cover let
\[
 q=n_u,\qquad p=n_v,\qquad r=\min_{w>v}n_w ,
\]
taking \(r=\infty\) if \(v\) is maximal. Let \(c_r(0)=0\) and
\(c_r(k)=(2k-1)r\) at positive integers \(k\), with value \(+\infty\)
if \(r=\infty\). Put
\begin{equation}\label{eq:order}
 B_N(u,v)=N(p+q)+
  \min_{k\in\{0,\dots,N-1\}}\big[p(N-1-k)+c_r(k)\big].
\end{equation}

\begin{theorem}\label{thm:helper}
For every such partial order with disjoint blocks,
\[
 \CG(K(P))=N\max_{u\lessdot v}(n_u+n_v),\qquad
 \CE(K(P))=\max_{u\lessdot v} B_N(u,v).
\]
If \(0=\lambda_1<\lambda_2<\cdots<\lambda_N\) and \(N\ge2\),
replace \(B_N(u,v)\) by
\begin{equation}\label{eq:order0}
 N(p+q)+(N-2)\min(p,2r).
\end{equation}
\end{theorem}

For finite \(r\) and \(N\ge2\), the minimum in \eqref{eq:order}
only needs the three candidates \(k=0,1,N-1\), because the price is
affine on the positive integers. The extra costs are
\[
 p(N-1),\qquad p(N-2)+r,\qquad (2N-3)r .
\]
The middle one is strictly best when \(r<p<2r\) and \(N\ge3\).
For a chain of widths \(4,3,2\) and \(N=3\), the first cover costs
26 and the second 19.

\begin{figure}[ht]
\centering
\includegraphics[width=.94\linewidth]{order.pdf}
\caption{Three layers on a chain. Reading the last block once at a
common time uses two scalar entries. It saves three on the middle
block, for a net saving of one.}
\label{fig:order}
\end{figure}

\subsection{Upper bound for positive rates}

Take a violation of \(X_u\le X_v\) in layer \(j\) and write
\(C=X_u,\ A=X_v\).
For \(j=1\) take a late common time.
For \(j\ge2\) it suffices to derive the cost \(B_j(u,v)\).
This quantity is nondecreasing in \(j\), since the old choices
increase and a newly available last choice costs at least the
previous last choice. For \(k=0\), apply Proposition~\ref{prop:signed}.
For \(1\le k\le j-1\) of finite cost, take a successor \(w>v\)
of minimal width
and put \(D=X_w\). Every legal atom obeys \(0\le C\le A\le D\).
Use \(P_t\) from \eqref{eq:filter} and set \(s_0=\lambda_k\),
\[
 H_T(x)=\prod_{i\le k}(1-e^{T(\lambda_i-x)})
        \prod_{k<i<j}(1-e^{T(\lambda_i-x)})^2 .
\]
For any fixed \(t,\eps>0\) and sufficiently large \(T\),
\(H_T\ge0\) and \(H_T+\eps\ge P_t\) on \(x\ge s_0\).
Near slower nodes use continuity of \(P_t\). To the right of the
last slower node away from these neighborhoods \(H_T\) converges
uniformly to one. In the remaining compact region the simple
factors tend uniformly to one and at least one squared factor diverges,
while all others stay bounded away from zero.

For the left interval use
\begin{equation}\label{eq:aux}
 G_b(x)=e^{-b(x-s_0)}
  \prod_{i<k}\left[(e^{-x}-e^{-\lambda_i})^2+e^{-b(s_0-\lambda_i)}\right].
\end{equation}
It is nonnegative and at every input node is at most \(2^{k-1}\).
At a node to the left its own constant factor cancels the growing
exponential. For fixed \(t,T,\eps>0\) and all sufficiently large \(b\),
\begin{equation}\label{eq:guard}
 \eps G_b(x)\ge |P_t(x)|+|H_T(x)|\qquad(0\le x\le s_0).
\end{equation}

Indeed if there is a sequence of exceptions with \(b\to\infty\),
pass to a limiting point. Away from the slower nodes the left side
diverges. At \(s_0\) the exponential is bounded below by one, the
factors stay away from zero and the right side tends to zero.
At an earlier \(\lambda_i\) every other factor stays away from zero.
Within \(1/b\) of \(\lambda_i\), the constant in that factor times
the prefactor is at least \(e^{-1}\). Farther than \(1/b\) along the
convergent sequence the squared term times the prefactor is at least
\(e^{b(s_0-\lambda_i)/2}e^{-2s_0}/b^2\) eventually.
Both contradict failure of \eqref{eq:guard}.

It follows that
\begin{equation}\label{eq:posettest}
 e^{-\beta(x-\lambda_j)}
   [(H_T(x)+\eps)A-P_t(x)C+\eps G_b(x)D]
\end{equation}
is valid on all atoms. With \(\gamma=C_j-A_j>0\), choose
\(\beta\) to make the faster contributions bounded using
\(2A_i+C_i+2^{k-1}D_i\) less than \(\gamma/4\).
Then make \((1-P_t(\lambda_j))C_j<\gamma/4\) by increasing \(t\).
Choose \(0<\eps\le1\) so
\(\eps\sum_{i\le j}e^{\beta(\lambda_j-\lambda_i)}
 (A_i+2^{k-1}D_i)<\gamma/4\).
Finally choose \(T\) and then \(b\).
Both \(H_T,P_t\) vanish at the slower nodes, and \(H_T(\lambda_j)\le1\).
This gives a strictly negative score. The three blocks \(A,C,D\)
use at most \(2j-1-k,j,2k-1\) readings per coordinate, respectively.
The last count holds because the product in \eqref{eq:aux} is a
polynomial of degree at most \(2k-2\) in \(e^{-x}\).
This proves the upper bound.

\subsection{Lower bound for positive rates}

Fix a cover \(u\lessdot v\). There are positive totals with
\(X_u=X_v\) and all other covers strict. Indeed contract this
cover, remove its loop, and assign strictly increasing positive
numbers in a topological order of the resulting directed graph.
A cycle after contraction would imply another directed path from
\(u\) to \(v\), impossible for a cover. Divide each total evenly
within its block and increase \(X_u\) by a small \(\delta>0\),
again dividing evenly. Call the resulting vector \(Y\).
Choose \(\delta\) so small that decreasing any single coordinate
at \(u\) by \(2\delta\) or increasing any single coordinate at
\(v\) by \(2\delta\) gives an interior point of \(K(P)\).
In particular both complete blocks are necessary to refute
\(Y\). Taking a largest cover proves the fixed-rate formula through
Theorem~\ref{thm:grid}.

Put \(Y\) at the fastest rate and \(R b_0\) on the slower layers
for any fixed interior \(b_0\). Suppose arbitrarily large \(R\)
admit certificates shorter than \(B_N(u,v)\). Pass to a sequence with
the counts \(r_e\) fixed. As usual each coordinate at \(u,v\) needs
at least \(N\) observations, by the uniform single-coordinate repair.
This settles \(N=1\).

Let \(U\) consist of the coordinates with \(r_e<2N-1\) at vertices
\(w\ge v\). Each such vertex has a retained coordinate. If \(v\)
had none, the budget would already include \(p(N-1)\) above
\(N(p+q)\). If a strict successor had none, its block alone would
cost at least \(r(2N-1)\) in addition to that base. Both costs
suffice to contradict the assumed shorter certificate.
The set of retained vertices is upward closed. Assign strictly
increasing positive totals to them, positive entries on retained
coordinates, and zeros elsewhere. This exhibits an open set relative
to \(\R^U\) in \(K(P)_U\). Apply Lemma~\ref{lem:restrict} and
normalize the endpoint as in \eqref{eq:smallnodes}.
Each slower-node value tends to zero. The endpoint limit \(z\)
is nonzero in the dual and satisfies \(\inn{z}{Y}\le0\).
The strict repairs of \(Y\) imply that \(z_e>0\) on \(v\)
and \(z_e<0\) on \(u\).

In each strict successor \(w>v\) select a coordinate \(e(w)\)
of smallest count. Define
\[
 g_n(x)=\sum_{w>v} f_{n,e(w)}(x),\qquad
 M=\sum_{w>v}r_{e(w)} .
\]
All selected coordinates are in \(U\).
Putting one on each and zero elsewhere gives an amplitude of the
restricted cone, by upward closure of the strict successors.
Adding a one on any retained coordinate \(a\) at \(v\) also gives
such an amplitude. Therefore
\begin{equation}\label{eq:aggregate}
 g_n(x)\ge0,\qquad f_{n,a}(x)+g_n(x)\ge0\qquad(x\ge0).
\end{equation}
The single nonnegative sum \(g_n\) has at most \(M\) terms.
The strict successors together cost at least \(rM\).
With no successor set \(M=0,\ g_n=0\) and take this cost as zero.
An individual successor need not be feasible in isolation.

Let \(k=\lceil M/2\rceil\), \(\lambda_0=0\).
If \(k\ge N-1\) the successors have already cost at least
\(r(2N-3)\). Otherwise, for every fixed \(t>\lambda_k\),
\begin{equation}\label{eq:helpersmall}
 g_n(t)\longrightarrow0 .
\end{equation}
For \(M=0\) this is immediate. If, on a subsequence,
\(g_n(t)\ge\eta>0\), put \(M+1\) probes in the open interval
immediately to the left of each of the first \(k\) nodes.
Lemma~\ref{lem:probes} supplies a uniformly positive high point
in each interval. The \(k\) node values tend to zero.
Together with \(t\) this forces at least \(2k+1\) terms by
Lemma~\ref{lem:sign}, contrary to \(M\le2k\).

For a retained coordinate \(a\) at \(v\), put \(2N\) probes in
each \((\lambda_i,\lambda_{i+1})\), \(0\le i\le N-2\).
The positive endpoint supplies a high point in each such interval.
By \eqref{eq:aggregate} and \eqref{eq:helpersmall}, all those with
\(i\ge k\) must be positive eventually. Only convergence at finitely
many fixed points has been used.

Thus at least \(N-1-k\) adjacent pairs have the same sign, giving
\(r_a\ge N+(N-1-k)\). This holds automatically for unretained
coordinates at \(v\). Summation gives at least
\[
 N(p+q)+p(N-1-k)+rM\ge B_N(u,v),
\]
a contradiction. Each cover gives its own hard input. Choose one
maximizing \eqref{eq:order}.

\subsection{A zero input rate}

At \(j=1\) a late common time suffices. For \(j\ge2\) there are two upper bounds. Using the simple zero at the endpoint
as in Corollary~\ref{cor:zero} costs
\(p(2j-2)+qj\) at \(j\ge2\). With a strict successor, take \(k=j-1\)
and \(H_T=P_t\) with equal scales in \eqref{eq:posettest}.
If \(j=2\), \(P_t\) is already nonnegative everywhere and the
auxiliary term is unnecessary. Otherwise in \eqref{eq:aux}
replace the entire bracket for \(i=1\) by \(1-e^{-x}\). Divide
\eqref{eq:guard} by this factor for \(x>0\).
The quotient \((1-e^{-tx})/(1-e^{-x})\) extends continuously to
zero with value \(t\), so the same domination proof applies.
At zero both sides of the undivided inequality are zero.
This gives \(2j-4\) readings per auxiliary coordinate and establishes
the upper bound in \eqref{eq:order0}.

For the lower bound the same repairs, retained subspace and
normalization apply. At \(N=2\) the main coordinates alone suffice.
Otherwise let \(k=\lfloor M/2\rfloor+1\). If \(k\ge N-1\),
\(M\ge2(N-2)\) already suffices. If \(k<N-1\), in the argument
for \eqref{eq:helpersmall} omit the high point before the first node,
which is now zero. Lemma~\ref{lem:sign} would force at least
\((k+1)+(k-1)=2k>M\) terms. For coordinates at \(v\), omit that
same first high point. There are still \(N-1-k\) adjacent equal pairs.
The added cost is therefore at least
\[
 p(N-1-k)+rM
 \ \ge\ p(N-1-k)+2r(k-1)\ \ge\ (N-2)\min(p,2r).
\]
With no strict successor use \(k=1\) and omit the terms involving
\(r\). This completes the proof.\hfill\(\square\)

\paragraph{An external coordinate saves one reading.}
For block sizes \(1,2,1\) on a chain, the cone is
\(c\le a+b\le d\). Equation~\eqref{eq:order} gives \(5N-3\)
for \(N\ge2\). For the first comparison, its projection on
\((a,b,c)\) allows both supply axes, so its price in \(W_u\)
is \(5N-2\). Using all four coordinates there costs \(5N-1\)
because \(d\) then meets every nonzero support.
The vector \((1,1,3,4)\) forces the first three coordinates,
and the second comparison costs at most \(4N-1\) in \(W_u\).
Thus \(W_u=5N-2\) and the inequality in Theorem~\ref{thm:faces}
is strict. The auxiliary coordinate \(d\) is absent from the first
comparison, yet partial use of it gives the optimal price.

\section{Scope and verification}\label{sec:scope}

\paragraph{A different question with noise.}
An exact certificate need not remain effective on a bounded time
interval or at fixed precision. Here is a simple sufficient design
for a promised decision problem. Suppose that either the input has
a common legal mixture or it has a prescribed list of \(N\ge2\)
rates with at least one layer at maximum-norm distance at least
\(\gamma>0\) from \(K\). For \(T>0\) choose \(0<\tau\le T/(2N-2)\)
and put \(r_i=e^{-\lambda_i\tau}\). On the common mesh
\(0,\tau,\ldots,(2N-2)\tau\), use the coefficients of
\[
 p_j(r)=\prod_{i\ne j}\left(\frac{r-r_i}{1+r_i}\right)^2,
 \qquad g=\min_j p_j(r_j)>0 .
\]
Each polynomial is nonnegative and has coefficient one-norm
\(p_j(-1)=1\) by alternating signs. Its weighted combination of
exact observations belongs to \(K\) for legal mixtures and equals
\(p_j(r_j)x_j\) for a prescribed-list input. A deterministic entrywise
error of size \(\delta\) therefore permits reliable classification
if \(2\delta<\gamma g\). One tests whether every weighted vector is
within \(\delta\) of \(K\). This is only a sufficient bound.
It illustrates why an observation count without a time or precision
constraint needs a separate stability analysis.

\paragraph{Formal coverage.}
The accompanying source package verifies three exact results under
their stated positive-rate hypotheses. The Lean declarations are
\begin{itemize}
\item \texttt{ConeCosts.on\_grid\_iff} for Theorem~\ref{thm:grid}
(against finite fixed-rate conic combinations),
\item \texttt{ConeCosts.off\_grid\_integral\_iff} and
\texttt{ConeCosts.off\_grid\_iff} for Theorem~\ref{thm:oriented},
\item \texttt{Spectral.triangle\_exact\_integral} and
\texttt{Spectral.triangle\_exact\_cost} for the three-vertex case
of Theorem~\ref{thm:metric}.
\end{itemize}
The budget equivalences use \(N=n+1\). The integral version takes
a finite measure and an integrable vector of admissible single-atom
readings. A separate formulation allows any competitor class between
finite combinations and the reading closure. The package was rebuilt
from its extracted sources with Lean 4.37.1 and a pinned Mathlib
revision. Kernel replay covered all 30 project modules.
The reports check 49 declarations for axiom dependencies. The union
of these dependencies consists of \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}.
These counts describe verification work. The general growth law,
the near-zero lemma, the closure gap, the poset formula and the
remaining extensions are proved here on paper only.

\paragraph{Questions left open.}
Theorem~\ref{thm:slope} determines the coefficient of \(N\) for
all cones in the model. It leaves a bounded integer correction.
Which geometric data determine that correction? Can a change of
spacings with fixed \(N\) change the exact worst cost? For a fixed
number of layers greater than two, what is the largest dimension-dependent
cost of passing to the reading closure? The results here do not
constitute a priority claim. The cited literature identifies earlier
tools and related problems, and further comparison is warranted.

\clearpage
\paragraph{Use of AI.}
OpenAI Codex assisted with mathematical development, preparation of
the manuscript, and computational checks. The general results rely
on the proofs in the text.

\end{document}